\documentclass[11pt,reqno]{amsart}

\usepackage[T1]{fontenc}
\usepackage{amsmath,amssymb,amsthm,mathtools,array,booktabs,enumitem,xurl}
\usepackage{microtype}
\usepackage[margin=1in]{geometry}
\usepackage{tikz}
\usetikzlibrary{arrows.meta,patterns}
\usepackage[colorlinks=true,urlcolor=blue,linkcolor=black,citecolor=black,hypertexnames=false]{hyperref}

\hypersetup{
  pdftitle={Quantum Waves Spread Like Heat in Weakly Disordered Crystals, with No Time Limit},
  pdfauthor={Dave Goel}
}
\dimen\footins=9.2in
\skip\footins=5pt plus 2pt minus 2pt
\definecolor{greennew}{HTML}{15803D}
\definecolor{greennewfill}{HTML}{86EFAC}
\definecolor{greenprior}{HTML}{059669}
\definecolor{greenpriorfill}{HTML}{D1FAE5}
\definecolor{grayopen}{HTML}{E2E8F0}
\definecolor{grayedge}{HTML}{64748B}
\definecolor{redexcluded}{HTML}{DC2626}
\definecolor{redexcludedfill}{HTML}{FCA5A5}
\definecolor{blueaccent}{HTML}{1D4ED8}
\definecolor{ink}{HTML}{111827}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{conjecture}[theorem]{Conjecture}
\theoremstyle{definition}

\newtheorem{openquestion}[theorem]{Open Question}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\newcommand{\R}{\mathbb{R}}
\newcommand{\C}{\mathbb{C}}
\newcommand{\Z}{\mathbb{Z}}
\newcommand{\T}{\mathbb{T}}

\newcommand{\E}{\mathbb{E}}
\renewcommand{\P}{\mathbb{P}}
\newcommand{\1}{\mathbf{1}}
\newcommand{\dd}{\,\mathrm{d}}

\DeclareMathOperator{\rank}{rank}
\DeclareMathOperator{\supp}{supp}
\DeclareMathOperator{\dist}{dist}
\DeclareMathOperator{\Schur}{Schur}
\DeclareMathOperator{\diag}{diag}

\numberwithin{equation}{section}

\title[Quantum Diffusion in the Anderson Model]{Quantum Waves Spread Like Heat in Weakly Disordered Crystals, with No Time Limit}
\author{Dave Goel}

\begin{document}

\maketitle
\thispagestyle{empty}

\begin{center}
\vspace{-1.2\baselineskip}
\footnotesize $\vphantom{1}$\href{https://doi.org/10.5281/zenodo.25345195}{December 17, 2026, 21:08 UTC}\footnotemark[1] \textperiodcentered{} \href{https://mathpreprints.org/FKWZQ.YPNIP}{mathpreprints.org/FKWZQ.YPNIP}
\end{center}
\vspace{0.3\baselineskip}

\begin{abstract}
In three or more dimensions, a quantum particle in a weakly disordered crystal is expected to diffuse. For the lattice Anderson model at disorder strength $\lambda$, diffusion was known only up to times that are a fixed power of $1/\lambda$. We remove this time limit for uniform disorder, in an energy band near the bottom of the free spectrum. As $\lambda\to0$, we prove that the position of a wave packet with energies in this band, in units of $\sqrt T/\lambda$, converges in law to an explicit mixture of Gaussians at every time $T\gg\lambda^{-2}$, in probability over the disorder and with no averaging in time. For every fixed small $\lambda$, we prove that every fixed quantile of the time- and disorder-averaged displacement is of order $\sqrt T$, that the disorder-averaged mean-square displacement grows at least linearly in $T$, and that the regularized Kubo--Greenwood conductivity stays above a constant times $\lambda^{-2}$, with zero Drude weight. We build on the recent proof that the spectrum in this band is purely absolutely continuous.\footnotemark[2]
\end{abstract}
{\renewcommand{\footnotesize}{\scriptsize}\footnotetext[1]{Public chronology (UTC; \href{https://github.com/david44hello/paper_anderson-quantum-diffusion-no-time-limit/tree/main/timestamps}{timestamp proofs} on GitHub):
\begin{itemize}[leftmargin=1.05em,topsep=0.5pt,itemsep=0pt,parsep=0pt]\raggedright
\item \textbf{2026-12-17, 21:08 UTC} --- This paper, v1: \href{https://doi.org/10.5281/zenodo.25345195}{doi:10.5281/zenodo.25345195} (latest \href{https://doi.org/10.5281/zenodo.25345194}{25345194}) $\cdot$ \href{https://github.com/david44hello/paper_anderson-quantum-diffusion-no-time-limit/tree/v1}{GitHub v1} $\cdot$ \href{https://hexagonmath.org/2612.03662}{Hexagon} (12-18)
\item \textbf{2026-12-17, 21:48 UTC} --- H.~Fu and S.~Wang, \href{https://hexagonmath.org/2612.03607}{Hexagon 2612.03607}
\item \textbf{2026-12-22, 09:38 UTC} --- B.~A.~Bassett, \href{https://hexagonmath.org/2612.05921}{Hexagon 2612.05921}
\item \textbf{2026-12-22, 11:00 UTC} --- This paper, v2: \href{https://doi.org/10.5281/zenodo.25522677}{doi:10.5281/zenodo.25522677} $\cdot$ \href{https://github.com/david44hello/paper_anderson-quantum-diffusion-no-time-limit/tree/v2}{GitHub v2}
\item \textbf{2026-12-23, 01:24 UTC} --- This paper, v3: \href{https://doi.org/10.5281/zenodo.25548471}{doi:10.5281/zenodo.25548471} $\cdot$ \href{https://github.com/david44hello/paper_anderson-quantum-diffusion-no-time-limit/tree/v3}{GitHub v3}
\item \textbf{\detokenize{2026-12-23, 02:05} UTC} --- This paper, v4: \href{https://doi.org/10.5281/zenodo.25549029}{doi:10.5281/zenodo.\detokenize{25549029}} $\cdot$ \href{https://github.com/david44hello/paper_anderson-quantum-diffusion-no-time-limit/tree/v4}{GitHub v4}
\item \textbf{2026-12-24, 01:52 UTC} --- This paper, v5: \href{https://doi.org/10.5281/zenodo.25577581}{doi:10.5281/zenodo.25577581} $\cdot$ \href{https://github.com/david44hello/paper_anderson-quantum-diffusion-no-time-limit/tree/v5}{GitHub v5}
\end{itemize}}}
{\renewcommand{\footnotesize}{\scriptsize}\footnotetext[2]{\raggedright Lean~4 source: \url{https://github.com/david44hello/paper_anderson-quantum-diffusion-no-time-limit/tree/v5/lean} (checked with \texttt{lake comparator} using \texttt{nanoda}~0.4.32; Palomar entry: \url{https://palomar-registry.org/entry?id=PALOMAR-2026-12-24-000009&version=1} ). Theorems~\ref{thm:quenched_heat} and~\ref{thm:fixed_lambda} and Corollary~\ref{cor:simon} are proved in Lean for every $\varepsilon_0\in(0,1/100)$, with no step of this paper and no result of the literature assumed. The almost surely absolutely continuous spectrum in~$I_d$ at small~$\lambda$ and the construction of~\cite{OAI} are proved there as well, in Lean libraries of Y.~Xu and B.~A.~Bassett, which were changed so that they cover every small damping~$\eta$. Some proofs take another route. Corollary~\ref{cor:simon} is derived from \cite[Theorem~III]{Bas26}, which is proved in Bassett's library, and not from Theorem~\ref{thm:fixed_lambda}(2). Propositions~\ref{prop:continuous_eta}, \ref{prop:joint_transfer}, \ref{prop:boltzmann}, \ref{prop:row_accuracy} and~\ref{prop:bothfixed} and Lemmas~\ref{lem:first_exposure}, \ref{lem:uniform_r}, \ref{lem:energy_align}, \ref{lem:local_rec} and~\ref{lem:active_tails}, and parts of Lemmas~\ref{lem:telescope} and~\ref{lem:mass_comm} are proved in other forms, which the claim map describes. Not formalized: the limit~\eqref{eq:approxY} of Lemma~\ref{lem:approxY} (only steps of its proof are in Lean), the formula for~$D_0$ near the bottom of the spectrum, the smoothness of~$r_{\mathrm{free}}$, of~$D_0$ and of the energy shells (continuity of the first two is proved, and it is enough), Remark~\ref{rem:scope}, and Section~\ref{sec:discussion}.}}
\setcounter{footnote}{2}

\section{Introduction}\label{sec:intro}

In 1958 Anderson \cite{And58} argued that disorder can stop a quantum particle in a crystal. If the disorder is weak and the dimension is at least three, the opposite is expected: the particle scatters off the random potential again and again, it loses the memory of its direction, and in the long run it spreads like heat. At a large time $T$ its distance from the starting point should be of order $\sqrt T$, while in a perfect crystal it is of order $T$. A proof of this for the Anderson model is asked for on both of Simon's lists of open problems. In Problem~12 of the list of 1984 \cite{Sim84} he asked for absolutely continuous spectrum at weak disorder and for an upper bound of order $t$ on the mean-square displacement. In the list of 2000 \cite{Sim00}, Problem~1 asks for an energy range with purely absolutely continuous spectrum, and Problem~3 asks for diffusion, that is, for a mean-square displacement that grows like $ct$.

\begin{figure}[t]
\centering
\begin{tikzpicture}[x=1.84cm,y=0.150cm,font=\small]
\def\kin{(2,4) -- (10,20)}
\def\bdh{(2,4.444) -- (10,22.222)}
\begin{scope}[yshift=5.35cm]
\fill[grayopen] (2,4) -- (10,20) -- (10,30) -- (2,30) -- cycle;
\fill[pattern=north east lines,pattern color=grayedge!50] (2,4) -- (10,20) -- (10,30) -- (2,30) -- cycle;
\fill[greenpriorfill] (2,4) -- (10,20) -- (10,22.222) -- (2,4.444) -- cycle;
\draw[greenprior,line width=0.8pt] \bdh;
\draw[greenprior,line width=2pt] \kin;
\draw[ink] (2,0) rectangle (10,30);
\node[anchor=south west,inner sep=2pt] at (2,30.2) {\textbf{(a)} Previously known};
\node[fill=grayopen,inner sep=3pt] at (4.6,22) {\textbf{?}\quad no proof of diffusion};
\node[anchor=east,fill=grayopen,inner sep=2pt] (bdhlab) at (9.85,26.6) {\footnotesize time averages, Gaussian disorder, $T\le\lambda^{-2-2/9+\delta}$ (2025)};
\draw[-{Stealth[length=4pt]},ink] (9.1,24.6) -- (9.1,19.35);
\node[anchor=east] (esylab) at (9.85,3.4) {\footnotesize disorder averages, just above $T=\lambda^{-2}$ (2007)};
\draw[-{Stealth[length=4pt]},ink] (7.6,5.2) -- (7.6,14.7);
\node[rotate=90] at (1.72,15) {time $T$};
\end{scope}
\begin{scope}[yshift=0cm]
\fill[greennewfill] (2,4) -- (10,20) -- (10,30) -- (2,30) -- cycle;
\fill[greenpriorfill] (2,4) -- (10,20) -- (10,22.222) -- (2,4.444) -- cycle;
\draw[greenprior,line width=0.8pt] \bdh;
\draw[greennew,line width=2pt] \kin;
\draw[ink] (2,0) rectangle (10,30);
\node[anchor=south west,inner sep=2pt] at (2,30.2) {\textbf{(b)} After this paper (energies in the band $I_d$)};
\node at (4.5,21.4) {\textbf{limit law at every time $T\gg\lambda^{-2}$}};
\foreach \xx in {2.6,4.5,6.4} {\draw[-{Stealth[length=5pt]},greennew,line width=1.2pt] (\xx,24.6) -- (\xx,29.4);}
\draw[grayedge,densely dotted,line width=0.6pt] (7.15,0) -- (7.15,14.3);
\draw[blueaccent,dash pattern=on 4pt off 2.5pt,line width=1pt,-{Stealth[length=5pt]}] (7.15,14.3) -- (7.15,29.4);
\node[anchor=west,text=blueaccent,align=left] at (7.21,25.6) {\footnotesize fixed $\lambda$, $T\to\infty$:\\[-2pt] \footnotesize spreading of order $\sqrt T$};
\node[anchor=west] at (4.3,3.4) {\footnotesize too early for diffusion};
\node[rotate=90] at (1.72,15) {time $T$};
\draw[-{Stealth[length=5pt]}] (4.7,-2.2) -- (7.3,-2.2);
\node[below] at (6,-2.5) {weaker disorder (smaller $\lambda$)};
\end{scope}
\end{tikzpicture}
\caption{Times at which diffusion is proved for the Anderson model in dimension three (schematic, both axes logarithmic). On the thick line $T=\lambda^{-2}$ the particle has scattered about once, and below it we are too early for diffusion. \textbf{(a)}~Previously known: a heat equation for the disorder average \cite{ESY08b}, at times too close to the thick line to be drawn apart from it, and time-averaged bounds for Gaussian disorder \cite{BDH25} up to the thin line. Not drawn here are the results of \cite{FW26}, for Gaussian disorder and up to every fixed power of $1/\lambda$, and of \cite{Bas26}, for fixed small $\lambda$ (Section~\ref{sec:history}). \textbf{(b)}~This paper: for uniform disorder and energies in a band $I_d$ near the bottom of the spectrum, we have the limit law as $\lambda\to0$ at every time $T\gg\lambda^{-2}$ (Theorem~\ref{thm:quenched_heat}). The pale strip is the region known from~(a). On the dashed line $\lambda$ is fixed and $T\to\infty$. There we prove spreading of order $\sqrt T$, but we do not have a limit law (Theorem~\ref{thm:fixed_lambda}).}
\label{fig:times}
\end{figure}

Let $\lambda$ be the strength of the disorder. The particle scatters about once in a time of order $\lambda^{-2}$, so we look for diffusion at times $T\gg\lambda^{-2}$. Erd\H{o}s, Salmhofer, and Yau \cite{ESY08b} proved that the disorder-averaged evolution follows a heat equation at times of order $\lambda^{-2-\kappa}$ for small $\kappa>0$, where $\kappa<1/9800$ in dimension three. For Gaussian disorder, Black, Drogin, and Hern\'andez \cite{BDH25} proved diffusive bounds for time averages, with high probability, beyond $\lambda^{-2}$ and up to $\lambda^{-2-\kappa_d+\delta}$ for any $\delta>0$, with an explicit $\kappa_d>0$, for example $\kappa_3=2/9$. In both results the time is at most a fixed power of $1/\lambda$. This is also true of the proof for Gaussian disorder by Fu and Wang \cite{FW26}, which allows any fixed power and all energies (Section~\ref{sec:history}).

In a given crystal, however, $\lambda$ is fixed, and diffusion is a statement about $T\to\infty$. We remove the upper limit on the time, for uniform disorder and for energies in a band $I_d$ near the bottom of the free spectrum (Figure~\ref{fig:times} and Table~\ref{tab:results}). If $\lambda\to0$ and $T\lambda^2\to\infty$, no matter how fast or how slowly, then the position of the particle at time $T$, in units of $\sqrt T/\lambda$, has an explicit limit law, a mixture of Gaussians (Theorem~\ref{thm:quenched_heat}). This is the law that was found in \cite{ESY08b} for the disorder average at shorter times. For a fixed small $\lambda$ we prove less, and only for the disorder average: at every large time $T$ a positive fraction of the packet is at a distance of order $\sqrt T$ (Theorem~\ref{thm:fixed_lambda}), and for a particle that starts at one site the mean-square displacement is at least $cT$ for all large $T$ (Corollary~\ref{cor:simon}). This lower bound has the order that Simon's Problem~3 asks for, at weak disorder and for the disorder average. Our starting point is the recent theorem in \cite{OAI} that the spectrum in $I_d$ is purely absolutely continuous, together with the multiscale construction behind it.

\begin{table}[t]
\centering
\caption{Diffusion in the lattice Anderson model at weak disorder.}
\label{tab:results}
\small
\renewcommand{\arraystretch}{1.18}
\begin{tabular}{@{} >{\raggedright\arraybackslash}p{3.1cm} >{\raggedright\arraybackslash}p{2.2cm} >{\raggedright\arraybackslash}p{3.3cm} >{\raggedright\arraybackslash}p{2.6cm} >{\raggedright\arraybackslash}p{3.8cm} @{}}
\toprule
Work & Disorder, energies & Times & Averages & Result \\
\midrule
Erd\H{o}s--Salmhofer--Yau \cite{ESY08b}, $d\ge3$ & i.i.d.\ with moment conditions; all energies & $T\sim\lambda^{-2-\kappa}$, with $\kappa<1/9800$ for $d=3$ & over the disorder & explicit heat equation for the joint density of position and momentum \\
Black--Drogin--Hern\'andez \cite{BDH25}, $d\ge2$ & Gaussian; all energies & $\lambda^{-2}\ll T\le\lambda^{-2-\kappa_d+\delta}$, with $\kappa_3=2/9$ & over time, with high probability & mean-square displacement at least $c\lambda^{-2}T$; most of the mass within $C\lambda^{-1}\sqrt T$ \\
Fu--Wang \cite{FW26}, $d\ge3$ & Gaussian; all energies & $\lambda^{-2}\ll T\le\lambda^{-A}$, for any fixed $A$ & none, with overwhelming probability & limit law of the position; mean-square displacement ${}\sim c\lambda^{-2}T$, explicit $c$ (in $L^1$ if $d=3$) \\
Bassett \cite{Bas26}, $d\ge3$ & uniform; all energies & fixed small $\lambda$, every $T\ge41\lambda^{-8}$ & over the disorder & a positive fraction at distances of order $\sqrt T/\lambda$ \\
\midrule
\textbf{Theorem~\ref{thm:quenched_heat}}, $d\ge3$ & uniform; energies in $I_d$ & every $T$ with $T\lambda^2\to\infty$, as $\lambda\to0$ & none, in probability & the limit law of the position, from the same heat equation \\
\textbf{Theorem~\ref{thm:fixed_lambda}(2)}, $d\ge3$ & uniform; energies in $I_d$ & fixed small $\lambda$, every large $T$ & over the disorder & a positive fraction of the mass at distances of order $\sqrt T$ \\
\textbf{Corollary~\ref{cor:simon}}, $d\ge3$ & uniform; all energies & fixed small $\lambda$, every large $T$ & over the disorder & mean-square displacement at least $cT$, with $c$ depending on $\lambda$ \\
\bottomrule
\end{tabular}
\end{table}

\subsection{The model and main results}\label{sec:model}

Fix an integer dimension $d \ge 3$. Let $V_x$ ($x\in\Z^d$) be independent random variables, uniform on $[-1,1]$, so that $\E[V_x] = 0$ and $\E[V_x^2] = 1/3$. We realize them as the coordinates $V_x(\omega) = \omega_x$ on the product space $\Omega = [-1,1]^{\Z^d}$ with the product measure $\P$. For $\lambda > 0$, the Anderson Hamiltonian $H = H_{\lambda,\omega}$ acts on $\ell^2(\Z^d)$ by
\begin{equation}\label{eq:H}
  (H_{\lambda,\omega}\psi)(x)
  = (H_0\psi)(x) + \lambda V_x(\omega)\psi(x), \qquad
  (H_0\psi)(x) = -\sum_{j=1}^d \bigl(\psi(x+e_j) + \psi(x-e_j)\bigr),
\end{equation}
where $e_1,\dots,e_d$ are the standard basis vectors of $\Z^d$. For $x\in\Z^d$ we also write $e_x\in\ell^2(\Z^d)$ for the unit vector at the site $x$. On the dual torus $\T^d = [-\pi,\pi)^d$ with normalized Haar measure $\dd q/(2\pi)^d$, the free operator $H_0$ is multiplication by the dispersion relation
\[
  a(q) = -2\sum_{j=1}^d \cos q_j, \qquad v(q) = \nabla a(q) = (2\sin q_1,\dots,2\sin q_d).
\]
Its spectrum is $[-2d,2d]$. Let $\varepsilon_0\in(0,1/100)$ be the small constant called $e_2$ in \cite[Theorem~1.1]{OAI}. Following \cite[(2)]{OAI}, we set
\begin{equation}\label{eq:Id}
  I_d = \begin{cases}
    (-6 + \varepsilon_0/2,\,-6 + \varepsilon_0), & d = 3,\\
    -2d + (1/200,\,1/100), & d \ge 4.
  \end{cases}
\end{equation}
For every $E \in I_d$, the energy shell $S_E = \{q \in \T^d : a(q) = E\}$ is a smooth compact hypersurface with $|\nabla a(q)| > 0$ everywhere on $S_E$. The same holds on a slightly larger compact interval $\overline{I_d^+} \subset (-2d,2d)$ that contains $\overline{I_d}$ in its interior \cite[Lemma~3.5]{OAI}. The free boundary resolvent $r_{\mathrm{free}}(E) = \langle e_0, (H_0 - E - i0)^{-1} e_0\rangle$ is smooth on $\overline{I_d^+}$, with strictly positive imaginary part
\[
  p_{\mathrm{free}}(E) := \Im r_{\mathrm{free}}(E) = \pi\rho_0(E) > 0,
\]
where $\rho_0(E) = (2\pi)^{-d} \int_{S_E} |\nabla a(q)|^{-1}\dd\sigma(q)$ is the free density of states and $\dd\sigma$ is the surface measure on $S_E$. The mean squared velocity on the energy shell is
\[
  \langle |v|^2\rangle_{S_E} := \frac{1}{(2\pi)^d \rho_0(E)} \int_{S_E} |v(q)|^2 \frac{\dd\sigma(q)}{|\nabla a(q)|} > 0.
\]
We define the Boltzmann--Drude diffusion constant on $I_d$ by
\begin{equation}\label{eq:D0}
  D_0(E) := \frac{3\langle |v|^2 \rangle_{S_E}}{2\pi d\,\rho_0(E)}.
\end{equation}
It is smooth and strictly positive, and it comes from the linear Boltzmann equation, in which a particle of energy $E$ scatters at the rate $2\gamma_0(E)$ with $\gamma_0(E) = \pi\rho_0(E)\lambda^2/3$ and takes a new momentum at random on the shell $S_E$, with density proportional to $1/|\nabla a|$. The diffusion constant of this motion is $\langle |v|^2\rangle_{S_E}/(2d\gamma_0(E)) = D_0(E)/\lambda^2$. For example, for $d=3$ and small $s>0$ the shell of energy $E=-6+s$ is close to a sphere of radius $\sqrt s$, and we have $D_0(-6+s)=8\pi\sqrt s\,(1+O(s))$.

Write $U_t = e^{-itH_{\lambda,\omega}}$ ($t \in \R$) for the unitary Schr\"odinger evolution and $G(z) = (H_{\lambda,\omega} - z)^{-1}$ ($\Im z > 0$) for the resolvent. We start the particle at the origin and restrict its energy to the band by a filter, a nonzero function $F \in C_c^\infty(I_d)$. The filtered initial state $F(H_{\lambda,\omega})e_0$ has positive mass, bounded below for all small $\lambda$ depending on $F$ (Lemma~\ref{lem:mass_comm}). At time $T>0$ we measure the position in units of $\sqrt T/\lambda$, and for a fixed sample $\omega$ of the disorder the law of the position is the probability measure on $\R^d$
\begin{equation}\label{eq:mu_quenched}
  \mu_{T,\lambda,\omega}
  := \frac{1}{\|F(H_{\lambda,\omega})e_0\|_2^2}
     \sum_{x \in \Z^d} \bigl|\langle e_x, e^{-iTH_{\lambda,\omega}} F(H_{\lambda,\omega}) e_0\rangle\bigr|^2
     \,\delta_{\lambda x / \sqrt{T}}.
\end{equation}

\begin{theorem}[Quenched quantum diffusion with no upper limit on the time]\label{thm:quenched_heat}
Fix $d \ge 3$ and a nonzero smooth filter $F \in C_c^\infty(I_d)$. Let $(\lambda_n, T_n)$ be any sequence with $\lambda_n \downarrow 0$ and $T_n \lambda_n^2 \to \infty$ (with no upper restriction on $T_n$). Let $\mu_\infty$ be the deterministic Gaussian heat-kernel mixture on $\R^d$ with density
\begin{equation}\label{eq:mu_inf}
  \frac{\dd\mu_\infty}{\dd y}(y)
  = \frac{1}{\int_{I_d} |F(E)|^2 \rho_0(E)\dd E}
    \int_{I_d} |F(E)|^2 \rho_0(E)\,
    \frac{\exp\!\bigl(-|y|^2 / (4 D_0(E))\bigr)}{(4\pi D_0(E))^{d/2}}\dd E.
\end{equation}
Then for every bounded continuous function $f \in C_b(\R^d)$,
\begin{equation}\label{eq:quenched_weak}
  \E\left|\int_{\R^d} f\dd\mu_{T_n,\lambda_n,\omega} - \int_{\R^d} f\dd\mu_\infty\right| \longrightarrow 0
  \qquad (n \to \infty).
\end{equation}
In particular, $\mu_{T_n,\lambda_n,\omega} \to \mu_\infty$ weakly in probability over $\omega \in \Omega$ at every deterministic observation time $T_n$.
\end{theorem}

The word ``quenched'' means that the limit holds for typical samples of the disorder and not only on average. The convergence is in probability, and we do not claim it almost surely. We also do not average over time. In \eqref{eq:mu_inf} we see a mixture over the energies, because the energy is conserved and each energy $E$ diffuses with its own constant, $D_0(E)$ in the units of \eqref{eq:mu_quenched}.

Since $T_n$ may grow as fast as we like, Theorem~\ref{thm:quenched_heat} also says something at a fixed small $\lambda$. With $F$ fixed, for every $f\in C_b(\R^d)$ and $\varepsilon>0$ there are $\lambda'>0$ and $M<\infty$ such that the expectation in \eqref{eq:quenched_weak}, with $(\lambda,T)$ in place of $(\lambda_n,T_n)$, is below $\varepsilon$ if $0<\lambda<\lambda'$ and $T\ge M\lambda^{-2}$. Otherwise some sequence would contradict the theorem. This is not yet a limit law at fixed $\lambda$, since $\lambda'$ depends on $\varepsilon$.

Now fix the disorder $\lambda>0$ and a nonzero $F \in C_c^\infty(I_d)$. Set $m_\lambda := \E\|F(H_{\lambda,\omega})e_0\|_2^2 > 0$, and let
\[
  \bar{\mu}_T(\{x\}) := \frac{1}{m_\lambda}\,\E\bigl|\langle e_x, e^{-iTH_{\lambda,\omega}} F(H_{\lambda,\omega}) e_0\rangle\bigr|^2
\]
be the disorder-averaged position law at time $T > 0$. We use two averages of it over time, the Ces\`aro average $\bar{\mu}^{\mathrm{Ces}}_T(\{x\}) := T^{-1}\int_0^T \bar{\mu}_t(\{x\})\dd t$ on $[0,T]$ and the Abel average $\nu_\eta(\{x\}) := 2\eta \int_0^\infty e^{-2\eta t}\,\bar{\mu}_t(\{x\})\dd t$ at rate $2\eta > 0$.

Let $X_l$ be multiplication by $x_l$, for each coordinate direction $l \in \{1,\dots,d\}$, and write $|X|^2 := \sum_l X_l^2$ and $|x|_\infty := \max_l|x_l|$. For the conductivity we need the bounded velocity operators $v_l := i[H_{\lambda,\omega}, X_l]$ and a trace. A family $B=B(\omega)$ of bounded operators is \emph{covariant} if a translation of $\omega$ translates the operator in the same way. On such families the trace per unit volume is $\mathcal{T}(B) := \E\langle e_0, B e_0\rangle$. The conductivity measures the correlation of the velocity with itself at the energy $E$. We define the Lorentzian-regularized Kubo--Greenwood conductivity at energy $E \in I_d$ and width $\eta > 0$, with physical constants suppressed, by
\begin{equation}\label{eq:sigma_def}
  \sigma_{\eta,l}(E)
  := \frac{1}{\pi}\,\mathcal{T}\bigl(v_l\,\Im G(E+i\eta)\,v_l\,\Im G(E+i\eta)\bigr).
\end{equation}
Let $\mathfrak{m}_l(B \times C) := \mathcal{T}(\1_B(H) v_l \1_C(H) v_l)$ be the current--current spectral measure on $\R^2$ of \cite[Section~2.7, (19)]{SB98}. With our choice of two Lorentzians we have
\[
  \sigma_{\eta,l}(E) = \frac{1}{\pi}\int_{\R^2} \frac{\eta}{(a-E)^2+\eta^2}\,\frac{\eta}{(b-E)^2+\eta^2}\dd\mathfrak{m}_l(a,b).
\]

\begin{theorem}[Fixed-disorder diffusive transport and metallic conductivity]\label{thm:fixed_lambda}
Fix $d \ge 3$. There is a threshold $\lambda_d > 0$ such that for every fixed $\lambda \in (0,\lambda_d)$ and every nonzero $F \in C_c^\infty(I_d)$:
\begin{enumerate}
  \item \emph{Time-averaged diffusive quantiles.} Every fixed quantile strictly between $0$ and $1$ of both the Abel average $\nu_\eta$ (at $\eta = 1/T$) and the Ces\`aro average $\bar{\mu}^{\mathrm{Ces}}_T$ has exact diffusive order $\sqrt{T}$:
  \begin{align}
    \lim_{a\downarrow 0}\limsup_{\eta\downarrow 0}\, \nu_\eta\bigl(\{x : \sqrt{\eta}\,|x| \notin [a, 1/a]\}\bigr) &= 0, \label{eq:abel_quant}\\
    \lim_{a\downarrow 0}\limsup_{T\to\infty}\, \bar{\mu}^{\mathrm{Ces}}_T\bigl(\{x : |x|/\sqrt{T} \notin [a, 1/a]\}\bigr) &= 0. \label{eq:cesaro_quant}
  \end{align}
  \item \emph{Deterministic-time tightness and positive diffusive fraction.} At deterministic times $T \to \infty$,
  \[
    \lim_{R\to\infty}\limsup_{T\to\infty}\, \bar{\mu}_T\bigl(\{|x|_\infty > R\sqrt{T}\}\bigr) = 0,
  \]
  and there exist constants $0 < c_1 < C_1 < \infty$ and $c_0 > 0$ (depending on $d,\lambda,F$) such that for all sufficiently large deterministic times $T$,
  \[
    \bar{\mu}_T\bigl(\{c_1\sqrt{T} \le |x|_\infty \le C_1\sqrt{T}\}\bigr) \ge c_0,
    \qquad
    \frac{1}{m_\lambda}\,\E\bigl\langle U_T F(H) e_0, |X|^2 U_T F(H) e_0\bigr\rangle \ge c_0 c_1^2\,T.
  \]
  \item \emph{Positive Kubo--Greenwood conductivity and zero Drude weight.} There is a constant $c_d > 0$ (depending only on $d$) such that for every fixed $\lambda \in (0,\lambda_d)$ and every direction $l \in \{1,\dots,d\}$,
  \begin{equation}\label{eq:kubo_main}
    \liminf_{\eta\downarrow 0}\inf_{E \in I_d} \sigma_{\eta,l}(E) \ge c_d\,\lambda^{-2},
  \end{equation}
  and the current--current spectral measure has zero diagonal mass on $I_d$:
  \begin{equation}\label{eq:zero_drude_main}
    \mathfrak{m}_l\bigl(\{(b,b) : b \in I_d\}\bigr) = 0.
  \end{equation}
\end{enumerate}
\end{theorem}

The proof gives no explicit value of $\lambda_d$. In part~(1) we control where the mass of the packet is, but we have no upper bound on the mean displacement, since a small part of the mass could be very far away. In part~(2) there is no average over time (Figure~\ref{fig:spacetime}). In part~(3), the power $\lambda^{-2}$ agrees with the Drude formula, in which the conductivity is proportional to the mean free time. The zero Drude weight \eqref{eq:zero_drude_main} means that no part of the packet moves ballistically: by \eqref{eq:drude_spec} the disorder-averaged mean-square displacement of the packet is $o(T^2)$.

\begin{figure}[t]
\centering
\begin{tikzpicture}[x=1.02cm,y=0.80cm,font=\small]
\fill[greennewfill] plot[domain=0:10.4,samples=90] (\x,{1.02*sqrt(\x)}) -- plot[domain=10.4:0,samples=90] (\x,{0.36*sqrt(\x)}) -- cycle;
\draw[greennew,line width=1.4pt] plot[domain=0:10.4,samples=90] (\x,{1.02*sqrt(\x)});
\draw[greennew,line width=1.4pt] plot[domain=0:10.4,samples=90] (\x,{0.36*sqrt(\x)});
\draw[redexcluded,line width=1.2pt,dash pattern=on 5pt off 3pt] (0,0) -- (3.55,4.35);
\node[text=redexcluded,anchor=west,align=left] at (3.62,4.12) {ballistic motion, $|x|\sim T$:\\ excluded by \eqref{eq:zero_drude_main}};
\node[anchor=west] at (10.45,3.29) {$C_1\sqrt T$};
\node[anchor=west] at (10.45,1.16) {$c_1\sqrt T$};
\node at (7.0,1.80) {\textbf{mass at least $c_0$ at every large time $T$}};
\draw[-{Stealth[length=5pt]},line width=0.7pt] (0,0) -- (11.3,0) node[below left] {time $T$};
\draw[-{Stealth[length=5pt]},line width=0.7pt] (0,0) -- (0,4.6) node[below left,rotate=90,anchor=south east] {distance $|x|_\infty$};
\end{tikzpicture}
\caption{The disorder-averaged packet at a fixed small disorder $\lambda$ (schematic). By Theorem~\ref{thm:fixed_lambda}(2), at every large time $T$ a fraction at least $c_0$ of the mass lies between the two curves $c_1\sqrt T$ and $C_1\sqrt T$, and the mass beyond $R\sqrt T$ is small if $R$ is large. By \eqref{eq:zero_drude_main}, no positive fraction of the packet moves at a positive speed (dashed line).}
\label{fig:spacetime}
\end{figure}

\subsection{What was known, and what stays open}\label{sec:history}

At times of order $\lambda^{-2}$ a typical particle has scattered a bounded number of times, and its motion follows a linear Boltzmann equation \cite{Che05,EY00,Spo77}. The heat equation appears only at longer times. In \cite{ESY08b}, and in the companion works \cite{ESY07,ESY08a} for a random Schr\"odinger operator on $\R^d$, the expansion of $e^{-itH}$ into Feynman graphs reaches the time $\lambda^{-2-\kappa}$. The result in \cite{ESY08b} holds for every initial state, with no restriction on the energy. It is a heat equation for the expected Wigner distribution, that is, for the joint density of position and momentum. In our units its diffusion constant is $D_0(E)$, and so the limit law in Theorem~\ref{thm:quenched_heat} is the one that \cite{ESY08b} found for the disorder average. Compared with \cite{ESY08b}, Theorem~\ref{thm:quenched_heat} has no upper limit on the time and no average over the disorder, but it needs uniform disorder and energies in $I_d$.

Black, Drogin, and Hern\'andez \cite{BDH25} avoid the expansion into graphs and work with self-consistent equations for the resolvent at heights $\Im z\ge\lambda^{2+\kappa_d-\delta}$ above the real axis, which correspond to times up to $1/\Im z$. For the resolvent they prove an almost sure scaling limit in dimensions $d\ge3$, at all energies in the free spectrum outside a finite set, and for the evolution they have diffusive bounds and no limit law.

After the first version of this paper was posted (see Footnote~1 for the dates), two further proofs of diffusion appeared, by Fu and Wang \cite{FW26} and by Bassett \cite{Bas26}. Fu and Wang treat Gaussian disorder. Our result (as in the first version itself) has no limit on the time, and theirs has no restriction on the energy. For a particle that starts at one site, and with no average over time, they prove the limit law, with overwhelming probability, at all times $\lambda^{-2}\ll T\le\lambda^{-A}$, for every fixed $A>2$. This law has the form of \eqref{eq:mu_inf} with $F=1$, integrated over all energies, and with the variance $1$ of their potential in place of our $1/3$. They also prove that the mean-square displacement is asymptotic to an explicit constant times $\lambda^{-2}T$. Their paper and ours do not use each other, and neither result contains the other. We have uniform disorder and energies in the band $I_d$, and we do not prove an asymptotic formula for the mean-square displacement. On the other hand, in Theorem~\ref{thm:quenched_heat} the time may grow faster than every power of $1/\lambda$, and in Theorem~\ref{thm:fixed_lambda} the disorder is fixed and $T\to\infty$.

Bassett treats uniform disorder, as we do, and a particle that starts at one site, with no restriction on the energy. By \cite[Theorem~III]{Bas26}, for every sufficiently small $\lambda$ and at every time $T\ge41\lambda^{-8}$, a fraction at least $p>0$ of the disorder-averaged mass is at distances between $a\sqrt T/\lambda$ and $A\sqrt T/\lambda$, where $p$, $a$, and $A$ depend only on $d$. The proof also starts from \cite{OAI}, and it does not use our results. As Bassett notes, this statement can also be deduced from Theorem~\ref{thm:quenched_heat}. The constants in our Theorem~\ref{thm:fixed_lambda}(2) may depend on $\lambda$.

For uniform disorder, it is proved in \cite{OAI} that in every dimension $d\ge3$ and for every fixed small $\lambda>0$ the spectrum in $I_d$ is almost surely purely absolutely continuous. This is what Simon's Problem~1 asks for, but, as noted in \cite[Section~1.2]{OAI}, it does not resolve the question of diffusion. By a general bound of Guarneri, in the form of \cite[Theorem~7(iii)]{SB98}, absolutely continuous spectrum implies a lower bound on time-averaged transport, but the exponent for the mean-square displacement is only $2/d$. In Theorem~\ref{thm:fixed_lambda}(2) and Corollary~\ref{cor:simon} we have the exponent $1$, at every large time.

\begin{remark}[Scope]\label{rem:scope}
In Theorem~\ref{thm:fixed_lambda}, ``metallic'' refers to the lower bound \eqref{eq:kubo_main} together with \eqref{eq:zero_drude_main}. We prove no upper bound on the conductivity. At fixed disorder we also do not prove an upper bound of order $T$ on the second moment \cite[Problem~12B]{Sim84}, the existence of the limit of $\sigma_{\eta,l}(E)$ as $\eta \downarrow 0$, or the asymptotic growth like $cT$ of the mean-square displacement that Simon's Problem~3 asks for, even after averaging over the disorder. We return to these questions in Section~\ref{sec:discussion}.
\end{remark}

\subsection{The idea of the proof}\label{sec:idea}

By Plancherel's theorem, a time average of the position law at times up to order $1/\eta$ is an energy average of the squared entries $\eta|G(E+i\eta)_{0x}|^2$ of the resolvent (Lemma~\ref{lem:plancherel}). So we study these entries as $\eta\to0$, and then we pass from time averages to a fixed time.

\emph{From artificial damping to the true resolvent (Section~\ref{sec:transfer}).} In \cite{OAI} the operator on a large torus is built in stages, and one starts with the free operator and an artificial damping, a complex number on the diagonal. In each stage and at each site, one removes a part of the damping and adds the next binary digit of the random potential. The digit has mean zero, and its variance is matched to the damping that is removed. To second order the two have the same average effect on the resolvent, and so the resolvent changes little. At the end the potential is the true one, a set $A$ of active sites keeps a small damping of size $\eta$, and the few other sites, called terminal, have no damping. We write $g$ for the resulting resolvent between active sites and call it the \emph{damped resolvent}. In \cite{OAI} this is done along a discrete sequence of values of $\eta$, for bounds on the diagonal of $g$. We need all small $\eta$ and control of all entries, so we run the construction for every $\eta$ (Proposition~\ref{prop:continuous_eta}). Next we show that the terminal sites carry very little spectral weight as $\lambda\to0$ (Lemma~\ref{lem:first_exposure}). A site becomes terminal only after a rare failure at or near it. Just before that, only finitely many binary digits of its own potential are known, and the rest is still random. So we can use spectral averaging, and what we lose there is much smaller than what we gain from the rarity of the failure. We conclude that the damped resolvent is close to the true resolvent in a normalized Hilbert--Schmidt norm (Proposition~\ref{prop:joint_transfer}).

\emph{An explicit random walk (Section~\ref{sec:boltzmann}).} Let $\eta r_x$ be the damping that is left at the site $x$. Up to the weights $\Im r_y$ and $\Im g_{xx}$, the numbers $\eta|g_{xy}|^2$ are the transition probabilities of a random walk on the active sites. Let $\mathcal{X}$ be the inverse of the Laplacian of this walk. When the damping scale goes from $t$ to $\theta t$ in one stage of the construction, $\mathcal{X}$ becomes $\theta\mathcal{X}$ plus $1-\theta$ times a diagonal matrix, up to a small relative error \cite[(154)]{OAI}. We observe that these affine maps telescope, and the result is an explicit walk (Lemma~\ref{lem:telescope}): the particle makes independent free flights, the number of flights has a geometric distribution, and each flight has the law $t_0|g^{(0)}_{xy}|^2$, where $g^{(0)}$ is the free resolvent with the damping of the first scale $t_0\approx\lambda^2/3$. This is the linear Boltzmann equation, and from its second moment we read off the constant $D_0(E)$ (Proposition~\ref{prop:boltzmann}). There is no restriction on how small $\eta$ is.

\emph{From time averages to a fixed time (Section~\ref{sec:dynamics}).} Let $W_k$ be multiplication by $e^{ik\cdot x}$, and let $\psi_k(s)$ be the root-mean-square size of the commutator $[W_k,U_s]$ on the packet. This number controls how much the characteristic function of the position law can change in a time $s$. Since the law of the disorder is invariant under translations, $\E\langle e_0,\,\cdot\,e_0\rangle$ is a trace, and by the trace property $\psi_k(s)$ does not change if the packet first evolves for some other time. It follows that $\psi_k(s+s')\le\psi_k(s)+\psi_k(s')$ (Lemma~\ref{lem:subadd}). If a nonnegative, even, subadditive function has a small average over $[0,2h]$, then it is small on all of $[0,h]$. So for small $\delta>0$ the position law changes little between $T$ and $(1+\delta)T$, and the limit of the time averages is also the limit at time $T$.

\emph{Fixed disorder (Sections~\ref{sec:fixed} and~\ref{sec:fixed_det}).} If $\lambda$ is fixed, the terminal sites may have a small positive density, and our bound on the error of the first step does not go to zero with $\eta$. In a second comparison we recover the values of a vector $v$ at the terminal sites from nearby values of $v$ at active sites and of $(H-E)v$, by solving the nearest-neighbor equation in one coordinate direction (Lemma~\ref{lem:local_rec}). This works outside a set of sites of small density, and this set carries only a small share of the mass, since the spectrum is absolutely continuous \cite{OAI}. For the damped resolvent, the bounds on $\mathcal{X}$ show that there is little mass at distances much shorter or much longer than $\eta^{-1/2}$ (Lemma~\ref{lem:active_tails}). The recovery and these bounds together give \eqref{eq:abel_quant}. If the averaged packet were concentrated near its starting point at some large time $T$, then by subadditivity it would stay concentrated at all times up to a large multiple of $T$, which contradicts \eqref{eq:abel_quant}. This is how we find the positive fraction in part~(2), and the tightness follows from \eqref{eq:abel_quant} and Lemma~\ref{lem:subadd}.

\emph{Conductivity (Section~\ref{sec:kubo}).} By a Kubo identity, $\pi\sigma_{\eta,l}(E)$ equals $\eta^2$ times the mean-square size of $[X_l,G(E+i\eta)]$. We bound this commutator from below by the phase commutator $[W_k,G]$ at $|k|=\lambda\sqrt\eta$, and we know the size of the latter from the explicit walk.

In the main text we give complete statements and the main steps. The longer proofs are in Appendices~\ref{app:certificate} to~\ref{app:tails}.

\section{From the damped resolvent to the true resolvent}\label{sec:transfer}

In this section we compare the true resolvent on a large torus with the damped resolvent of \cite{OAI}. We first recall how it is built, since we need the vocabulary below. The precise rules are in \cite[Section~2.2]{OAI}.

Each potential $\lambda V_x$ is written as a series of independent binary digits. The construction starts from the free operator, with an artificial damping $tr_x$ at every site $x$. Here $t$ is the damping scale, and $r_x$ is a bounded complex number with positive imaginary part. In a \emph{sweep}, the damping scale goes from $t$ to $\theta t$ with a ratio $\theta<1$. At one site after another, the next digit of the potential is revealed, a random number with mean zero and variance $(1-\theta)t$, and the damping at that site is reduced to $\theta t r_x$. The sites are treated in cubes, called \emph{tiles}. If the bounds on the damped resolvent near a tile fail, the change is undone, the active sites of the tile are marked \emph{pending}, and the tile is tried again with independent auxiliary digits in place of the true ones. At later stages a \emph{clearing} removes a small cluster of pending sites. For this it selects sites near the cluster, the \emph{heat pivots}, one at a time, and reveals all the remaining digits, the \emph{suffix}, at each of them. If the clearing succeeds, the cluster and its pivots become \emph{terminal}: they carry their true potential and no damping, and they never change again. If it fails, the change is undone, and the cluster and the pivots are marked pending. The sites that are not terminal are \emph{active}. The last sweep, called the final residual sweep, reveals the whole suffix at every active site, and the damping that remains there is $\eta r_x$. All the information revealed so far, also in failed attempts, is called the \emph{retained history}.

\subsection{The construction for every damping}\label{sec:scales}

Use the notation of \cite[Sections~2--8]{OAI}, with
\[
  n_0 = \lfloor \log_4(3/\lambda^2)\rfloor, \qquad
  u = (\lambda^2/3)4^{n_0} \in (1/4, 1], \qquad
  s_j = u 4^{-j}.
\]
Here $s_j$ is the variance of the part of $\lambda V_x$ that is not yet revealed at stage $j$. In particular, $s_{n_0}=\lambda^2/3$ is the full variance. For any $0 < \eta \le s_{n_0}/3$, choose an integer $m \ge n_0$ such that
\begin{equation}\label{eq:eta_schedule}
  \frac{\eta}{s_m} \in \Bigl[\frac{1}{3},\,\frac{4}{3}\Bigr], \qquad
  t_j := s_j + \eta \qquad (n_0 \le j \le m).
\end{equation}
Since $s_{m+1} = s_m/4$, the consecutive closed intervals $[s_m/3, 4s_m/3]$ meet at their endpoints and cover all of $(0, s_{n_0}/3]$ without gaps. Set $L = L_m := 4^{20m}$, $N = N_m := L^d$, and let $H_m$ be the periodic Anderson Hamiltonian on the torus $T_m := (\Z/L\Z)^d$ with independent uniform site potentials in $[-\lambda,\lambda]$. Write $\Lambda$ for the positive graph Laplacian on $T_m$ and $\Lambda^+$ for its pseudoinverse.

\begin{proposition}[The construction for every $\eta$]\label{prop:continuous_eta}
Fix $d \ge 3$. There exist $\lambda_d > 0$ and $b > 0$ such that for all $\lambda \in (0,\lambda_d)$, all $E \in \overline{I_d}$, and all $\eta \in (0, s_{n_0}/3]$ (with $m$, $t_j$, $T_m$ as in \eqref{eq:eta_schedule}), there is an event $\mathcal{S}$ in the joint space of the potentials and the auxiliary random signs and orders used by the construction, an active set $A \subset T_m$, terminal set $A^c = T_m \setminus A$, and diagonal matrix $R = \diag(r_i : i \in A)$ with the following properties (all constants uniform in $E$, $\eta$, and $\lambda < \lambda_d$):
\begin{enumerate}
  \item With $P : \ell^2(T_m) \to \ell^2(A)$ the coordinate restriction, the damped resolvent
  \[
    g := P(H_m - E - \eta P^* R P)^{-1} P^*
  \]
  exists on $\mathcal{S}$, and with $p_i := \Im r_i$, $q_i := \Im g_{ii}$, $\mathcal{F}_{ij} := \eta |g_{ij}|^2$, and the Ward Laplacian
  \begin{equation}\label{eq:WardD}
    \mathcal{D} := \diag(p_i q_i) - \diag(p)\,\mathcal{F}\,\diag(p),
  \end{equation}
  we have the Ward identity $\mathcal{F}p = q$, and $|A| \ge N/2$, $|r_i| \le C$, $c \le p_i \le C$, and $\max_{i \in A}|q_i - p_i| \le C\eta^{0.42\delta}$ ($\delta = 0.01$).
  \item The kernel of $\mathcal{D}$ consists of the constant vectors on $A$. Its pseudoinverse $\mathcal{X} = \mathcal{D}^+$ on neutral charges $y \in \ell^2(A)$ ($\sum_{i\in A} y_i = 0$) satisfies, with $\mathcal{X}(y) := \langle y, \mathcal{X}y\rangle$,
  \begin{align}
    \mathcal{X}(y) &\ge c\,t_{n_0}\eta\,\langle P^* y, \Lambda^+ P^* y\rangle, \label{eq:lowX}\\
    \mathcal{X}(y) &\le (1 + C\eta^\kappa)\sum_{i\in A} \frac{|y_i|^2}{p_i^2} + C\eta\,\langle P^* y, \Lambda^+ P^* y\rangle, \qquad \kappa = 0.005\delta. \label{eq:sharpX}
  \end{align}
  \item At every stage transition (including the final residual sweep), the new inverse form on neutral charges supported on the sites that are still active lies within multiplicative factors $1 \pm C t^{0.10\delta}$ of
  \begin{equation}\label{eq:affineX}
    \theta\,\mathcal{X}_{\mathrm{old}}(y) + (1-\theta)\sum_{i}\frac{|y_i|^2}{p_{i,\mathrm{old}}^2},
  \end{equation}
  where $t$ is the old scale, $\theta = t_{\mathrm{new}}/t \in [1/4, 4/7]$ is the scale ratio, and $y$ is extended by zero at the sites that became terminal. The numbers $r_i$ change only at the end of a stage, by at most $C t^{0.35\delta}$ per stage, and they do not change after the final residual sweep.
  \item Clearings are run only when $m \ge 4n_0$. At each clearing stage $l \in (n_0, J]$ ($J = \lfloor m/2\rfloor$), the fraction of torus sites deleted at stage $l$ is deterministically at most $C 4^{-l(8d - 1 - 0.46\delta)}$ (see the proof of \cite[Lemma~7.2]{OAI}). Consequently, the total terminal fraction obeys
  \begin{equation}\label{eq:deltaT}
    \delta_T := \frac{|A^c|}{N} \le \begin{cases}
      0, & n_0 \le m < 4n_0,\\
      C\sum_{l > n_0} 4^{-l(8d - 1 - 0.46\delta)} \le C'\lambda^{2(8d-1)-\delta}, & m \ge 4n_0,
    \end{cases}
  \end{equation}
  and after any clearing stage $j \le J = \lfloor m/2\rfloor$, the collapsed metric $d_{\mathrm{term}}$ in which edges incident to current terminals have cost zero and all other edges have cost one satisfies
  \begin{equation}\label{eq:terminalgeometry}
    d_{\mathrm{term}}(x,y) \ge \tfrac{1}{2}\dist(x,y) - t_j^{-1.03},
  \end{equation}
  where $\dist$ denotes graph distance on $T_m$.
  \item Failure probability, uniform over all $m \ge n_0$ and $E \in \overline{I_d}$:
  \begin{equation}\label{eq:failure}
    \P(\mathcal{S}^c) \le \exp(-4^{bm}).
  \end{equation}
\end{enumerate}
\end{proposition}

We prove Proposition~\ref{prop:continuous_eta} in Appendix~\ref{app:certificate}. In \cite[Proposition~2.1]{OAI} the damping is $\eta = s_m$ with $m\ge 4n_0$, and only some of the conclusions above are stated. The proof there works for all scale ratios in $[0.25,0.625]$. With \eqref{eq:eta_schedule}, the ratio of consecutive scales is
\[
  \frac{t_{j+1}}{t_j} \in \Bigl[\frac14,\frac7{16}\Bigr] \quad (n_0\le j<m), \qquad
  \frac{\eta}{t_m} \in \Bigl[\frac14,\frac47\Bigr],
\]
and so we stay in this range for every $\eta\in(0,s_{n_0}/3]$.

\subsection{The spectral weight of the terminal sites}\label{sec:first_exposure}

Write $\mu_x(B) := \langle e_x, \1_B(H_m) e_x\rangle$ for the local spectral measure of $H_m$ at site $x \in T_m$.

\begin{lemma}[Spectral weight of the terminal sites]\label{lem:first_exposure}
There exists a function $\epsilon_*(\lambda)$, decaying faster than every power of $\lambda$ as $\lambda \downarrow 0$ and independent of $m$, $\eta$, and $E \in \overline{I_d}$, such that for every site $x \in T_m$ and every nonnegative Borel function $h : \R \to [0,\infty)$,
\begin{equation}\label{eq:first_exposure}
  \E\bigl[\1_{\mathcal{S}}\1_{x \notin A}\,\mu_x(h)\bigr]
  \le \epsilon_*(\lambda)\int_{\R} h(v)\dd v.
\end{equation}
\end{lemma}

We prove Lemma~\ref{lem:first_exposure} in Appendix~\ref{app:certificate}. A site $x$ becomes terminal only after a failure in its own tile, or because it is chosen as a heat pivot near a pending site. At stage $j$ each of these has probability at most $\exp(-4^{cj})$. We stop just before the construction learns more than $j-n_0$ digits of $V_x$. At that moment $\lambda V_x$ still has a conditional density of size at most $C2^j$, and so spectral averaging over $V_x$ \cite[Lemma~9.1]{OAI} bounds the conditional expectation of $\mu_x(h)$ by $C2^j\int h$. Summing over $j>n_0$, we obtain \eqref{eq:first_exposure} with
\[
  \epsilon_*(\lambda) = C\sum_{j > n_0} 2^j\exp(-4^{cj}) .
\]

\subsection{Comparison in the Hilbert--Schmidt norm}\label{sec:boundedtransfer}

We write $o_\lambda(1)$ for a quantity that tends to zero as $\lambda\downarrow0$, uniformly in the other parameters.
For any matrix $B$ on $\ell^2(T_m)$ (or on a restriction $\ell^2(A)$), define the normalized Hilbert--Schmidt norm
\[
  \|B\|_{\eta,2}^2 := \frac{1}{N\eta}\,\|B\|_{\mathrm{HS}}^2.
\]
For $\zeta$ in a compact subset of the open upper half-plane $\C_+$, set $f_\zeta(u) := u / (1 - \zeta u)$. For self-adjoint matrices $B, C$,
\begin{equation}\label{eq:frank}
  f_\zeta(B) - f_\zeta(C) = (I - \zeta B)^{-1}(B - C)(I - \zeta C)^{-1}.
\end{equation}
Since $\|(I - \zeta B)^{-1}\|_{\mathrm{op}}$ and $\|f_\zeta(B)\|_{\mathrm{op}}$ are uniformly bounded on compact subsets of $\C_+$, we have
\begin{equation}\label{eq:f_bounds}
  \|f_\zeta(B) - f_\zeta(C)\|_{\eta,2}^2 \le C\|B - C\|_{\eta,2}^2,
  \qquad
  \|f_\zeta(B) - f_\zeta(C)\|_{\eta,2}^2 \le C\frac{\rank(B - C)}{N\eta}.
\end{equation}

\begin{proposition}[Comparison with the true resolvent]\label{prop:joint_transfer}
Let $G^{(m)}(z) := (H_m - z)^{-1}$, $B := \eta(H_m - E)^{-1}$, $B_A := P B P^*$, and set $S := \eta g = (B_A^{-1} - R)^{-1}$ on $\mathcal{S}$ and $P^* S P := 0$ on $\mathcal{S}^c$. Suppose $\max_{i \in A}|r_i - r_{\mathrm{free}}(E)| \le \omega_r(\lambda)$ on $\mathcal{S}$ with $\omega_r(\lambda) \to 0$ as $\lambda \downarrow 0$. (By Lemma~\ref{lem:uniform_r} below, this holds with $\omega_r(\lambda) = O(\lambda^{0.7\delta})$.) Then uniformly over $E \in \overline{I_d}$ and all $\eta \in (0, s_{n_0}/3]$,
\begin{equation}\label{eq:transferjoint}
  \E\bigl\|\eta G^{(m)}\bigl(E + \eta r_{\mathrm{free}}(E)\bigr) - P^* S P\bigr\|_{\eta,2}^2
  \le C\bigl(\omega_r(\lambda)^2 + \lambda + \epsilon_*(\lambda)\lambda^{-2} + \eta^{-1}\exp(-4^{bm})\bigr) = o_\lambda(1),
\end{equation}
and consequently
\begin{equation}\label{eq:rowtransfer}
  \frac{1}{N\eta}\,\E\sum_{x,y \in T_m}
  \Bigl|\bigl|\eta G^{(m)}\bigl(E + \eta r_{\mathrm{free}}(E)\bigr)_{xy}\bigr|^2 - |(P^* S P)_{xy}|^2\Bigr|
  = o_\lambda(1).
\end{equation}
\end{proposition}

We prove Proposition~\ref{prop:joint_transfer} in Appendix~\ref{app:certificate}. Write $f := f_{r_{\mathrm{free}}(E)}$, so that $f(B) = \eta G^{(m)}(E + \eta r_{\mathrm{free}}(E))$. Let $B'$ be the matrix $B$ with the eigenvalues of $H_m$ within $\lambda^2\eta$ of $E$ removed. On $\mathcal{S}$ we go from $f(B)$ to $P^*SP$ in four steps,
\[
  f(B)
  \;\to\; f(B')
  \;\to\; P^* f(P B' P^*) P
  \;\to\; P^* f(B_A) P
  \;\to\; P^* S P .
\]
In the first and the third step we change the matrix by one of small rank, and we use the rank bound in \eqref{eq:f_bounds}. In the second step we cut out the terminal sites, and their spectral weight is small by Lemma~\ref{lem:first_exposure}. In the last step we replace the constant $r_{\mathrm{free}}(E)$ by the damping $r_i$ at each active site.

\section{An explicit random walk}\label{sec:boltzmann}

In this section we find the walk behind the damped resolvent and compute its diffusion constant. The goal is the limit \eqref{eq:phys_row_L1} for the true resolvent on $\Z^d$.

\subsection{The affine maps telescope}\label{sec:telescope}

Fix $E \in \overline{I_d}$, $\lambda \in (0,\lambda_d)$, and $\eta \in (0, s_{n_0}/3]$, with $t_0 := t_{n_0} = s_{n_0} + \eta$ and $\tau := \eta / t_0 \in (0, 1/3]$. Let $r_{\mathrm{init}} = r_{\mathrm{init}}(E,\lambda,\eta)$ be the unique scalar solution, in the fixed rectangle $|\Re r|\le C$, $c\le\Im r\le C$ of \cite[Proposition~3.6]{OAI}, of the equation
\[
  r_{\mathrm{init}} = \frac{1}{N}\sum_{q \in \T_L^d} R(q), \qquad
  R(q) := \bigl(a(q) - E - t_0 r_{\mathrm{init}}\bigr)^{-1},
\]
where $\T_L^d := (2\pi/L)\Z^d \cap [-\pi,\pi)^d$. Set $p_{\mathrm{init}} := \Im r_{\mathrm{init}} > 0$ and $\gamma_{\mathrm{init}} := t_0 p_{\mathrm{init}} = \Im(t_0 r_{\mathrm{init}})$. Define $g^{(0)} := (H_0 - E - t_0 r_{\mathrm{init}})^{-1}$ on $T_m$ and $(F_0)_{ij} := t_0 |g^{(0)}_{ij}|^2$. Its Fourier symbol is
\begin{equation}\label{eq:F0_hat}
  \widehat{F}_0(k) := \sum_{j \in T_m} (F_0)_{0j}\,e^{ik\cdot j}
  = \frac{t_0}{N}\sum_{q \in \T_L^d} R(q)\,\overline{R(q - k)}, \qquad k \in \T_L^d,
\end{equation}
which is real and even, satisfies $|\widehat{F}_0(k)| \le 1$, and obeys the exact normalization $\widehat{F}_0(0) = 1$ (\cite[(18)--(19)]{OAI}). Thus $F_0$ is symmetric, entrywise nonnegative, and doubly stochastic. Set $D_{\mathrm{init}} := p_{\mathrm{init}}^2 (I - F_0)$ and $X_{\mathrm{init}} := D_{\mathrm{init}}^+$ on neutral charges on $T_m$.

\begin{lemma}[Uniform self-energy convergence]\label{lem:uniform_r}
On the success event $\mathcal{S}$ of Proposition~\ref{prop:continuous_eta}, uniformly over $E \in \overline{I_d}$, $\eta \in (0, s_{n_0}/3]$, and $i \in A$:
\begin{equation}\label{eq:uniform_r}
  |r_i - r_{\mathrm{init}}| \le C\,\lambda^{0.7\delta}, \qquad
  |r_{\mathrm{init}} - r_{\mathrm{free}}(E)| \le C\,t_0\log(1/t_0) \le C'\,\lambda^2\log(1/\lambda),
\end{equation}
and $|q_i - p_{\mathrm{init}}| \le C\,\lambda^{0.7\delta}$. In particular, $\max_{i \in A}|r_i - r_{\mathrm{free}}(E)| \le C\,\lambda^{0.7\delta}$ and $p_i q_i = p_{\mathrm{init}}^2(1 + O(\lambda^{0.7\delta}))$.
\end{lemma}

We prove Lemma~\ref{lem:uniform_r} in Appendix~\ref{app:symbol}. For the first bound we add up the small changes of $r_i$ over the stages. The second bound follows from \cite[Lemma~3.5 and Proposition~3.6]{OAI}, and the bound on $q_i$ follows from the first, since $|q_i-p_i|\le C\eta^{0.42\delta}$ by Proposition~\ref{prop:continuous_eta}.

\begin{lemma}[Telescoped reference inverse and linear Boltzmann generator]\label{lem:telescope}
Define the reference inverse form on neutral charges on $T_m$ by
\begin{equation}\label{eq:Xref}
  X_{\mathrm{ref}} := \tau X_{\mathrm{init}} + (1-\tau)\,p_{\mathrm{init}}^{-2} I, \qquad \tau = \frac{\eta}{t_0}.
\end{equation}
\begin{enumerate}
  \item On $\mathcal{S}$, for every neutral charge $y$ supported on $A$,
  \begin{equation}\label{eq:X_sandwich}
    (1 - \varepsilon_{\mathrm{form}})\,\langle y, P X_{\mathrm{ref}} P^* y\rangle
    \le \mathcal{X}(y)
    \le (1 + \varepsilon_{\mathrm{form}})\,\langle y, P X_{\mathrm{ref}} P^* y\rangle,
  \end{equation}
  where $\varepsilon_{\mathrm{form}} = O(\lambda^{0.20\delta})$.
  \item Let $D_{\mathrm{ref}} := X_{\mathrm{ref}}^{-1}$ on neutral charges on $T_m$, extended by $D_{\mathrm{ref}}\1 = 0$. Then
  \begin{equation}\label{eq:Dref_Boltzmann}
    D_{\mathrm{ref}} = p_{\mathrm{init}}^2\,(I - Q), \qquad
    Q := \sum_{r=1}^\infty \tau(1-\tau)^{r-1}\,F_0^r,
  \end{equation}
  where $Q$ is symmetric, entrywise nonnegative, and doubly stochastic.
  \item For every $k \in \T_L^d$, the normalized plane wave $\chi_k(x) := N^{-1/2} e^{ik\cdot x}$ satisfies $D_{\mathrm{ref}}\chi_k = p_{\mathrm{init}}^2 m_\tau(k)\,\chi_k$, where $m_\tau(0) := 0$ and for $k \neq 0$,
  \begin{equation}\label{eq:m_tau}
    m_\tau(k) := \frac{1 - \widehat{F}_0(k)}{\tau + (1-\tau)(1 - \widehat{F}_0(k))} \in [0,2],
    \qquad
    1 - m_\tau(k) = \frac{\tau \widehat{F}_0(k)}{1 - (1-\tau)\widehat{F}_0(k)}.
  \end{equation}
\end{enumerate}
\end{lemma}

\begin{proof}
For~(1), Lemma~\ref{lem:uniform_r} gives $(1 - C\lambda^{0.7\delta})p_{\mathrm{init}}^{-2} \le p_{i,\mathrm{old}}^{-2} \le (1 + C\lambda^{0.7\delta})p_{\mathrm{init}}^{-2}$ uniformly at every stage. Every term in the iterated affine expansion of \eqref{eq:affineX} from $X_{n_0} = X_{\mathrm{init}}$ is nonnegative, and compression to surviving neutral charges commutes with the affine update (\cite[(6)]{OAI}). Comparing the positive terms term by term with one common diagonal factor $1 \pm C\lambda^{0.7\delta}$ and the telescoping product of stage errors $\prod_{n \ge n_0}(1 \pm C t_n^{0.10\delta}) = 1 \pm O(\lambda^{0.20\delta})$ yields \eqref{eq:X_sandwich} with $\varepsilon_{\mathrm{form}} = O(\lambda^{0.20\delta})$.

For~(2) and~(3), on the eigenbasis $\{\chi_k : k \in \T_L^d \setminus \{0\}\}$, writing $f = \widehat{F}_0(k) \in [-1,1]$, the eigenvalue of $X_{\mathrm{ref}}$ is $\tau/(p_{\mathrm{init}}^2(1-f)) + (1-\tau)/p_{\mathrm{init}}^2 = (1 - (1-\tau)f)/(p_{\mathrm{init}}^2(1-f))$. Inverting gives
\[
  \widehat{D}_{\mathrm{ref}}(k)
  = p_{\mathrm{init}}^2\,\frac{1 - f}{1 - (1-\tau)f}
  = p_{\mathrm{init}}^2\Bigl(1 - \frac{\tau f}{1 - (1-\tau)f}\Bigr)
  = p_{\mathrm{init}}^2\,m_\tau(k),
\]
using $1 - (1-\tau)f - \tau f = 1 - f$. Expanding $\tau f/(1 - (1-\tau)f) = \sum_{r=1}^\infty \tau(1-\tau)^{r-1} f^r$ gives \eqref{eq:Dref_Boltzmann}; since $F_0$ is symmetric, entrywise nonnegative, and doubly stochastic, so is $Q$.
\end{proof}

\subsection{The diffusion constant}\label{sec:symbol}

\begin{proposition}[Boltzmann--Drude asymptotics of $1 - \widehat{F}_0(k)$ and $1 - m_\tau(k)$]\label{prop:boltzmann}
Uniformly for $E \in \overline{I_d}$, as $\lambda \downarrow 0$ and $|k|/\gamma_{\mathrm{init}} \to 0$ ($k \in \T_L^d$):
\begin{equation}\label{eq:F0_quad}
  1 - \widehat{F}_0(k)
  = \frac{\langle |v|^2\rangle_{S_E}}{4 d\,\gamma_{\mathrm{init}}^2}\,|k|^2
    \Bigl(1 + O\Bigl(\frac{|k|}{\gamma_{\mathrm{init}}}\Bigr) + O\bigl(\gamma_{\mathrm{init}}\log(1/\gamma_{\mathrm{init}})\bigr)\Bigr)
    + O\bigl(\gamma_{\mathrm{init}}^{-1}\,e^{-\gamma_{\mathrm{init}} L/(8d)}\bigr).
\end{equation}
Consequently, setting $\eta_{\mathrm{eff}} := \eta\,p_{\mathrm{init}}$ (so $\tau = \eta/t_0 = \eta_{\mathrm{eff}}/\gamma_{\mathrm{init}}$), uniformly over $\xi \in \R^d$ in a compact set, $\alpha$ in a compact subset of $(0,\infty)$, and $E \in \overline{I_d}$, for every sequence with $\lambda \downarrow 0$, $\eta/\lambda^2 \to 0$, and $k \in \T_L^d$ satisfying $|k - \lambda\xi\sqrt{2\eta_{\mathrm{eff}}/\alpha}| \le \pi\sqrt{d}/L$:
\begin{equation}\label{eq:m_tau_limit}
  1 - m_\tau(k) \longrightarrow \frac{1}{1 + D_0(E)\,|\xi|^2 / \alpha}
\end{equation}
with no upper restriction on $\eta^{-1}$.
\end{proposition}

We prove Proposition~\ref{prop:boltzmann} in Appendix~\ref{app:symbol}. The main term of \eqref{eq:F0_quad} is half the second moment, in the direction of $k$, of one free flight. The flight has an exponentially distributed duration $\mathfrak{t}$ with rate $2\gamma_{\mathrm{init}}$ and a velocity $v$ chosen at random on $S_E$, so that
\[
  \frac12\,\bigl\langle (k\cdot v)^2\bigr\rangle_{S_E}\,\E[\mathfrak{t}^2]
  = \frac12\cdot\frac{\langle|v|^2\rangle_{S_E}|k|^2}{d}\cdot\frac{2}{(2\gamma_{\mathrm{init}})^2}
  = \frac{\langle |v|^2\rangle_{S_E}}{4 d\,\gamma_{\mathrm{init}}^2}\,|k|^2 .
\]
The last error term in \eqref{eq:F0_quad} comes from the finite torus, and we have to divide it by $\tau$, which can be as small as $4^{-m}$ up to a constant. This is harmless, because $\gamma_{\mathrm{init}}L\ge c\,4^{19m}$ and the error term is exponentially small in $\gamma_{\mathrm{init}}L$. For this reason we need no upper limit on the time $1/\eta$.

\subsection{From the walk to the resolvent on the lattice}\label{sec:schur_inf}

On $\mathcal{S}$, the Ward identity $\mathcal{F}p = q$ makes $P_i(j) := \mathcal{F}_{ij} p_j / q_i$ ($j \in A$) a probability distribution on $A$ for each $i \in A$, with characteristic function $\varphi_i(k) := \sum_{j \in A} P_i(j)\,e^{ik\cdot(j-i)}$ ($k \in \T_L^d$). Let $f := \chi_k|_A$. A direct calculation from \eqref{eq:WardD} gives the exact row identity:
\begin{equation}\label{eq:row_identity}
  (\mathcal{D} f)_i = p_i q_i\,\chi_k(i)\,\bigl(1 - \varphi_i(k)\bigr) \qquad (i \in A).
\end{equation}

\begin{proposition}[Convergence to the walk]\label{prop:row_accuracy}
\leavevmode
\begin{enumerate}
  \item On $\mathcal{S}$, uniformly in $E \in \overline{I_d}$, $\eta \in (0, s_{n_0}/3]$, and $k \in \T_L^d$:
  \begin{equation}\label{eq:active_row_l2}
    \frac{1}{N}\sum_{i \in A} \bigl|\varphi_i(k) - (1 - m_\tau(k))\bigr|^2
    \le C\bigl(\varepsilon_{\mathrm{form}}^2 + \delta_T + \lambda^{1.4\delta}\bigr) = o_\lambda(1).
  \end{equation}
  \item Let $G(z) = (H_{\lambda,\omega} - z)^{-1}$ be the infinite-volume resolvent on $\ell^2(\Z^d)$. Uniformly over $\xi \in \R^d$ in a compact set, $\alpha$ in a compact subset of $(0,\infty)$, and $E \in \overline{I_d}$, for every sequence with $\lambda \downarrow 0$, $\eta/\lambda^2 \to 0$, and $k = \lambda\xi\sqrt{2\eta p_{\mathrm{free}}(E)/\alpha} \in \R^d$,
  \begin{equation}\label{eq:phys_row_L1}
    \E\left|\eta\sum_{x \in \Z^d} e^{ik\cdot x}\bigl|G\bigl(E + \eta r_{\mathrm{free}}(E)\bigr)_{0x}\bigr|^2
      - \frac{1}{1 + D_0(E)|\xi|^2/\alpha}\right| \longrightarrow 0.
  \end{equation}
  Equivalently, for every $\varepsilon > 0$ there are $\lambda', \kappa' > 0$ such that the left-hand side is less than $\varepsilon$ whenever $\lambda < \lambda'$ and $\eta/\lambda^2 < \kappa'$, uniformly in these $\xi$, $\alpha$ and $E$.
\end{enumerate}
\end{proposition}

We prove Proposition~\ref{prop:row_accuracy} in Appendix~\ref{app:infinite}. For~(1), we apply $\mathcal{D}$ to the plane wave $f=\chi_k|_A$. By Lemma~\ref{lem:telescope}(1), $\mathcal{D}$ is close, as a quadratic form, to the Schur complement of $D_{\mathrm{ref}}$ onto the active sites. To compute this Schur complement on $f$, we extend $f$ to the few terminal sites so that $D_{\mathrm{ref}}$ vanishes there. By the maximum principle for the walk $Q$ the extension is bounded by $N^{-1/2}$, and so it differs from $\chi_k$ by at most $2\delta_T^{1/2}$ in norm. It follows that $\mathcal{D}f$ is close to $p_{\mathrm{init}}^2m_\tau(k)f$, and with \eqref{eq:row_identity} we obtain \eqref{eq:active_row_l2}.

For~(2), we round $k$ to a frequency of the torus and consider the Fourier sums
\[
  \Sigma_x := \eta\sum_{y\in T_m} e^{ik\cdot(y-x)}\bigl|G^{(m)}\bigl(E+\eta r_{\mathrm{free}}(E)\bigr)_{xy}\bigr|^2 , \qquad x\in T_m .
\]
By \eqref{eq:active_row_l2} and Proposition~\ref{prop:joint_transfer}, they are close to $1-m_\tau(k)$ at most sites: the average over $x$ of $|\Sigma_x-(1-m_\tau(k))|$ tends to zero in expectation. The law of $H_m$ is invariant under translations of the torus, so $\E|\Sigma_x-(1-m_\tau(k))|$ is the same for every $x$, and it tends to zero at $x=0$. The resolvent decays exponentially on the scale $1/\eta$, and the side $L=4^{20m}$ of the torus is much larger, so we may replace the torus by $\Z^d$. Then \eqref{eq:phys_row_L1} follows from \eqref{eq:m_tau_limit}.

\section{From time averages to a fixed time}\label{sec:dynamics}

In this section we pass from the resolvent to the evolution and prove Theorem~\ref{thm:quenched_heat}. For $k \in \R^d$, define the unitary spatial phase $(W_k\psi)(x) := e^{ik\cdot x}\psi(x)$ on $\ell^2(\Z^d)$. Fix a nonzero $F \in C_c^\infty(I_d)$, and define the quenched unnormalized characteristic function
\[
  Z_{t,k}(\omega) := \langle U_t F(H) e_0, W_k U_t F(H) e_0\rangle
  = \sum_{x \in \Z^d} e^{ik\cdot x}\bigl|\langle e_x, U_t F(H) e_0\rangle\bigr|^2,
\]
whose total mass is $Z_{t,0}(\omega) = \|F(H) e_0\|_2^2$, independent of $t$.

\subsection{Mass, commutators, and the Plancherel identity}\label{sec:plancherel}

\begin{lemma}[Deterministic mass and commutator bounds]\label{lem:mass_comm}
For $F \in C_c^\infty(\R)$ with Fourier transform $\widehat{F}(\xi) := \int_{\R} F(u)e^{-i\xi u}\dd u$ and $\lambda > 0$, set $C_F^{(1)} := (2\pi)^{-1}\int_{\R}|\xi|\,|\widehat{F}(\xi)|\dd\xi$ and $C_F^{(2)} := 2\sqrt{d}\,C_F^{(1)}$. Then for every $\omega \in \Omega$ and $k \in \R^d$:
\begin{enumerate}
  \item $\|F(H_{\lambda,\omega}) - F(H_0)\|_{\mathrm{op}} \le C_F^{(1)}\lambda$, and hence
  \[
    \Bigl|\|F(H_{\lambda,\omega}) e_0\|_2^2 - \int_{\R}|F(E)|^2\rho_0(E)\dd E\Bigr|
    \le 2\|F\|_\infty C_F^{(1)}\lambda + (C_F^{(1)})^2\lambda^2.
  \]
  \item $\|[W_k, F(H_{\lambda,\omega})]\|_{\mathrm{op}} \le C_F^{(2)}|k|$.
\end{enumerate}
\end{lemma}

In the next two lemmas $\eta_{\mathrm{phys}}$ is the imaginary part of the energy. It differs from the parameter $\eta$ of Section~\ref{sec:transfer} by the factor $p_{\mathrm{free}}(E)$, since $\Im(E+\eta r_{\mathrm{free}}(E))=\eta\,p_{\mathrm{free}}(E)$.

\begin{lemma}[Plancherel identity and replacement of the filter]\label{lem:plancherel}
Fix $F \in C_c^\infty(I_d)$, $\lambda \in (0,1]$, and $\eta_{\mathrm{phys}} > 0$. With $M := 2d+2$ and $C_1(F) := 2M\|F'\|_\infty^2 + 2\|F\|_\infty^2$, for every $\omega \in \Omega$ and every $k \in \R^d$:
\begin{equation}\label{eq:plancherel_exact}
  2\eta_{\mathrm{phys}}\int_0^\infty e^{-2\eta_{\mathrm{phys}} t} Z_{t,k}(\omega)\dd t
  = \frac{\eta_{\mathrm{phys}}}{\pi}\int_{\R}\langle G(E+i\eta_{\mathrm{phys}}) F(H) e_0, W_k G(E+i\eta_{\mathrm{phys}}) F(H) e_0\rangle\dd E,
\end{equation}
and
\begin{align}
  &\left|2\eta_{\mathrm{phys}}\int_0^\infty e^{-2\eta_{\mathrm{phys}} t} Z_{t,k}(\omega)\dd t
    - \frac{\eta_{\mathrm{phys}}}{\pi}\int_{I_d} |F(E)|^2 \sum_{x \in \Z^d} e^{ik\cdot x}|G_{0x}(E+i\eta_{\mathrm{phys}})|^2\dd E\right| \notag\\
  &\qquad\le 2\|F\|_\infty\sqrt{\frac{C_1(F)}{\pi}\,\eta_{\mathrm{phys}}} + \frac{C_1(F)}{\pi}\,\eta_{\mathrm{phys}}. \label{eq:plancherel_replace}
\end{align}
\end{lemma}

\begin{lemma}[Change of the complex energy]\label{lem:energy_align}
Let $K := \supp(F) \subset I_d$ be compact, and choose an open neighborhood $U$ with $K \subset U \Subset I_d$. There exists $\eta_* = \eta_*(d,F) > 0$ such that for every $\eta_{\mathrm{phys}} \in (0,\eta_*]$ and every $\tilde{E} \in K$, there is a unique $E = E(\tilde{E},\eta_{\mathrm{phys}}) \in U$ solving
\[
  E + \eta_{\mathrm{phys}}\frac{\Re r_{\mathrm{free}}(E)}{p_{\mathrm{free}}(E)} = \tilde{E}.
\]
Setting $\eta(\tilde{E}) := \eta_{\mathrm{phys}}/p_{\mathrm{free}}(E(\tilde{E},\eta_{\mathrm{phys}})) > 0$, we have the exact identity
\[
  E(\tilde{E},\eta_{\mathrm{phys}}) + \eta(\tilde{E})\,r_{\mathrm{free}}\bigl(E(\tilde{E},\eta_{\mathrm{phys}})\bigr) = \tilde{E} + i\eta_{\mathrm{phys}},
\]
with $|E(\tilde{E},\eta_{\mathrm{phys}}) - \tilde{E}| \le C_{d,F}\eta_{\mathrm{phys}}$, and $\eta(\tilde{E}) \in (0, s_{n_0}/3]$ whenever $\eta_{\mathrm{phys}} \le c_{d,F}\lambda^2$.
\end{lemma}

We prove Lemmas~\ref{lem:mass_comm} to~\ref{lem:energy_align} in Appendix~\ref{app:elementary}. The first is Duhamel's formula, the second is Plancherel's theorem in time together with the bound $|F(u)-F(E)|\le\|F'\|_\infty|u-E|$, and the third is a contraction argument. We need Lemma~\ref{lem:energy_align} because in \eqref{eq:phys_row_L1} the resolvent is taken at the complex energy $E+\eta r_{\mathrm{free}}(E)$, and in Lemma~\ref{lem:plancherel} it is taken at $\tilde E+i\eta_{\mathrm{phys}}$.

\subsection{Subadditivity in time}\label{sec:subadd}

For $k \in \R^d$ and $s \in \R$, define
\[
  \psi_k(s) := \Bigl(\E\bigl\|[W_k, U_s] F(H) e_0\bigr\|_2^2\Bigr)^{1/2}.
\]

\begin{lemma}[Shift invariance, subadditivity, and averaging]\label{lem:subadd}
For every $k \in \R^d$, $t, s, u, v \in \R$, and $h > 0$:
\begin{enumerate}
  \item $\E\|[W_k, U_s] U_t F(H) e_0\|_2^2 = \psi_k(s)^2$.
  \item $\psi_k(-s) = \psi_k(s)$ and $\psi_k(u+v) \le \psi_k(u) + \psi_k(v)$.
  \item $\sup_{0 \le s \le h} \psi_k(s) \le \frac{2}{h}\int_0^{2h} \psi_k(u)\dd u$.
  \item $\E|Z_{t+s,k}(\omega) - Z_{t,k}(\omega)| \le (\E\|F(H)e_0\|_2^2)^{1/2}\psi_k(s)$.
  \item With $\eta := 1/(2h)$,
  \begin{equation}\label{eq:psi_laplace}
    \sup_{0 \le s \le h}\psi_k(s)
    \le 4e\left(2\eta\int_0^\infty e^{-2\eta u}\,\E\bigl[Z_{u,0}(\omega) - \Re Z_{u,k}(\omega)\bigr]\dd u\right)^{1/2}
        + 4 C_F^{(2)} |k|.
  \end{equation}
\end{enumerate}
\end{lemma}

We prove Lemma~\ref{lem:subadd} in Appendix~\ref{app:elementary}. The key is~(1). Let $C_s := [W_k,U_s]F(H)$. If we translate the disorder, then $C_s$ is translated as well, up to a phase. As in a trace, it follows that $\E\|C_sU_te_0\|_2^2=\E\|(C_sU_t)^*e_0\|_2^2=\E\|U_t^*C_s^*e_0\|_2^2$, and this does not depend on $t$, since $U_t^*$ is unitary. Then~(2) follows from $[W_k,U_{u+v}]=[W_k,U_u]U_v+U_u[W_k,U_v]$, and~(3) follows if we average $\psi_k(s)\le\psi_k(s+u)+\psi_k(u)$ over $u\in[0,h]$. Part~(4) is the Cauchy--Schwarz inequality together with~(1). Part~(5) follows from~(3), since $[W_k,U_u]F(H)e_0$ and $(W_k-I)U_uF(H)e_0$ differ by at most $C_F^{(2)}|k|$ in norm, and the square of the norm of the second vector is $2(Z_{u,0}-\Re Z_{u,k})$.

\subsection{Proof of Theorem~\ref*{thm:quenched_heat}}\label{sec:proof_thm1}

\begin{proof}[Proof of Theorem~\ref{thm:quenched_heat}]
Fix nonzero $F \in C_c^\infty(I_d)$, a sequence $(\lambda_n, T_n)$ with $\lambda_n \downarrow 0$ and $T_n\lambda_n^2 \to \infty$, and $\xi \in \R^d$. Put $k_n := \lambda_n\xi/\sqrt{T_n}$, $Y_n(\tau;\omega) := Z_{\tau T_n, k_n}(\omega)$, and
\[
  Y_\infty(\tau) := \int_{I_d}|F(E)|^2 \rho_0(E)\,e^{-D_0(E)|\xi|^2\tau}\dd E.
\]
Deterministically, $|Y_n(\tau;\omega)| \le \|F\|_\infty^2$ and $|Y_\infty(\tau)| \le \|F\|_\infty^2$.

\emph{Step 1 ($L^1(\P)$ Laplace convergence for every $\alpha > 0$).}
Fix $\alpha > 0$ and set $\eta_{\mathrm{phys}, n} := \alpha / (2T_n)$. Since $T_n\lambda_n^2 \to \infty$, we have $\eta_{\mathrm{phys},n}/\lambda_n^2 = \alpha/(2T_n\lambda_n^2) \to 0$, so for all large $n$ Lemma~\ref{lem:energy_align} produces for each $\tilde{E} \in K = \supp(F)$ a unique $E_n(\tilde{E}) = \tilde{E} + O(\eta_{\mathrm{phys},n}) \in U \Subset I_d$ and admissible $\eta_n(\tilde{E}) = \eta_{\mathrm{phys},n}/p_{\mathrm{free}}(E_n(\tilde{E})) \in (0, s_{n_0}/3]$ with $E_n(\tilde{E}) + \eta_n(\tilde{E}) r_{\mathrm{free}}(E_n(\tilde{E})) = \tilde{E} + i\eta_{\mathrm{phys},n}$. Note that
\[
  \frac{\eta_{\mathrm{phys},n}}{\pi} = \frac{\eta_n(\tilde{E})\,p_{\mathrm{free}}(E_n(\tilde{E}))}{\pi} = \eta_n(\tilde{E})\,\rho_0(E_n(\tilde{E})) = \eta_n(\tilde{E})\,\rho_0(\tilde{E})\,(1 + O(\eta_{\mathrm{phys},n})),
\]
and $k_n = \lambda_n\xi\sqrt{2\eta_{\mathrm{phys},n}/\alpha} = \lambda_n\xi\sqrt{2\eta_n(\tilde{E})p_{\mathrm{free}}(E_n(\tilde{E}))/\alpha}$. Applying Proposition~\ref{prop:row_accuracy}(2) at $E = E_n(\tilde{E})$, integrating over $\tilde{E} \in K$ against $|F(\tilde{E})|^2\dd\tilde{E}$ via Fubini, and combining with Lemma~\ref{lem:plancherel} \eqref{eq:plancherel_replace} (whose deterministic error is $O_F(\sqrt{\eta_{\mathrm{phys},n}}) \to 0$) yields
\[
  \E\left|\alpha\int_0^\infty e^{-\alpha\tau} Y_n(\tau;\omega)\dd\tau
    - \int_{I_d} |F(E)|^2\frac{\rho_0(E)}{1 + D_0(E)|\xi|^2/\alpha}\dd E\right| \longrightarrow 0.
\]
Since $\alpha\int_0^\infty e^{-\alpha\tau} Y_\infty(\tau)\dd\tau = \int_{I_d}|F(E)|^2\rho_0(E)(1 + D_0(E)|\xi|^2/\alpha)^{-1}\dd E$, dividing by $\alpha > 0$ gives
\begin{equation}\label{eq:laplace_L1}
  \forall\,\alpha > 0, \qquad
  \E\left|\int_0^\infty e^{-\alpha\tau}\bigl(Y_n(\tau;\omega) - Y_\infty(\tau)\bigr)\dd\tau\right| \longrightarrow 0.
\end{equation}

\emph{Step 2 (Uniform $L^1(\P)$ equicontinuity).}
Fix any $\delta \in (0, 1/2)$ and apply Lemma~\ref{lem:subadd}(4)--(5) at $h = \delta T_n$ (so $\eta = 1/(2\delta T_n)$, corresponding to $\alpha = 1/\delta$). Since $|k_n| = |\xi|\lambda_n/\sqrt{T_n} \to 0$, Step~1 applied at wavevectors $0$ and $\xi$ with $\alpha = 1/\delta$ gives, uniformly over $\tau \in [1, 1+\delta]$,
\begin{align*}
  \limsup_{n\to\infty}\sup_{\tau \in [1, 1+\delta]} \E|Y_n(\tau;\omega) - Y_n(1;\omega)|
  &\le 4e\|F\|_\infty\left(\int_{I_d}|F(E)|^2\rho_0(E)\Bigl(1 - \frac{1}{1 + \delta D_0(E)|\xi|^2}\Bigr)\dd E\right)^{1/2}\\
  &\le C_*(F)\,|\xi|\,\sqrt{\delta}.
\end{align*}

\emph{Step 3 (Deterministic-time $L^1(\P)$ convergence of characteristic functions).}
Notice that $\mathcal{E} := \operatorname{span}_{\C}\{\tau \mapsto e^{-\alpha\tau} : \alpha > 0\}$ is dense in $L^1([0,\infty))$: any $g \in L^\infty([0,\infty))$ orthogonal to $\mathcal{E}$ satisfies $\int_0^1 x^{m-1} g(-\log x)\dd x = \int_0^\infty e^{-m\tau} g(\tau)\dd\tau = 0$ for all integers $m \ge 1$, hence $g = 0$ a.e.\ by Weierstrass approximation on $[0,1]$, and Hahn--Banach gives density.

Given $\varepsilon > 0$, use Step~2 and continuity of $Y_\infty$ to choose $\delta \in (0,1/2)$ so small that for all large $n$ and all $\tau \in [1,1+\delta]$, $\E|Y_n(\tau) - Y_n(1)| < \varepsilon/4$ and $|Y_\infty(\tau) - Y_\infty(1)| < \varepsilon/4$. Set $\phi_\delta := \delta^{-1}\1_{[1,1+\delta]} \in L^1([0,\infty))$, and choose $P(\tau) = \sum_{j=1}^M c_j e^{-\alpha_j\tau} \in \mathcal{E}$ with $\|\phi_\delta - P\|_{L^1} < \varepsilon/(8\|F\|_\infty^2)$. Then for all large $n$:
\[
  \E|Y_n(1) - Y_\infty(1)|
  \le \frac{\varepsilon}{2} + 2\|F\|_\infty^2\|\phi_\delta - P\|_{L^1}
      + \sum_{j=1}^M |c_j|\,\E\left|\int_0^\infty e^{-\alpha_j\tau}(Y_n(\tau) - Y_\infty(\tau))\dd\tau\right|.
\]
By \eqref{eq:laplace_L1}, the finite sum vanishes as $n \to \infty$, giving $\limsup_{n\to\infty}\E|Y_n(1) - Y_\infty(1)| \le 3\varepsilon/4 < \varepsilon$. Thus $\E|Z_{T_n, k_n}(\omega) - Y_\infty(1)| \to 0$.

\emph{Step 4 (Quenched weak convergence in probability).}
By Lemma~\ref{lem:mass_comm}(1), the mass $m_n(\omega) := \|F(H_{\lambda_n,\omega}) e_0\|_2^2$ converges uniformly in $\omega \in \Omega$ to $m_\infty := \int_{I_d}|F(E)|^2\rho_0(E)\dd E > 0$. Therefore, for every $\xi \in \R^d$, the characteristic function $\widehat{\mu}_{n,\omega}(\xi) := Z_{T_n, k_n}(\omega)/m_n(\omega)$ satisfies $\E|\widehat{\mu}_{n,\omega}(\xi) - \widehat{\mu}_\infty(\xi)| \to 0$, where $\widehat{\mu}_\infty(\xi) = Y_\infty(1)/m_\infty$ is the characteristic function of \eqref{eq:mu_inf}.

For any $R > 0$ and any $x \in \R^d$ with $|x|_\infty > R$, at least one coordinate has $|x_j| > R$, and for $|u| > R$, $\frac{R}{4}\int_{-2/R}^{2/R}(1 - \cos(\theta u))\dd\theta = 1 - \frac{\sin(2u/R)}{2u/R} \ge \frac{1}{2}$. Integrating against $\mu_{n,\omega}$ and summing over $j = 1,\dots,d$ gives the deterministic truncation bound
\begin{equation}\label{eq:truncation}
  \mu_{n,\omega}(\{|x|_\infty > R\})
  \le 2\sum_{j=1}^d \frac{R}{4}\int_{-2/R}^{2/R}\bigl(1 - \Re\widehat{\mu}_{n,\omega}(\theta e_j)\bigr)\dd\theta.
\end{equation}
Taking $\E$ and applying dominated convergence ($|1 - \Re\widehat{\mu}_{n,\omega}| \le 2$) gives
\[
  \limsup_{n\to\infty}\E\bigl[\mu_{n,\omega}(\{|x|_\infty > R\})\bigr]
  \le 2\sum_{j=1}^d \frac{R}{4}\int_{-2/R}^{2/R}\bigl(1 - \widehat{\mu}_\infty(\theta e_j)\bigr)\dd\theta
  \longrightarrow 0 \qquad (R \to \infty),
\]
since $\widehat{\mu}_\infty$ is continuous at $0$ with $\widehat{\mu}_\infty(0) = 1$.

Now fix $f \in C_b(\R^d)$ and $\varepsilon > 0$. Choose $R > 0$ so large that $\mu_\infty(\{|x|_\infty > R\}) < \varepsilon$ and $\limsup_{n\to\infty}\E[\mu_{n,\omega}(\{|x|_\infty > R\})] < \varepsilon$. Choose a Schwartz function $g$ on $\R^d$ with $\|g\|_\infty \le \|f\|_\infty + 1$ and $\sup_{|x|_\infty \le R}|f(x) - g(x)| < \varepsilon$. With the characteristic-function convention $\widehat{g}(\xi) := \int_{\R^d} g(x)e^{i\xi\cdot x}\dd x$, Fourier inversion gives $g(x) = (2\pi)^{-d}\int_{\R^d}\widehat{g}(\xi)e^{-i\xi\cdot x}\dd\xi$ with $\widehat{g} \in L^1(\R^d)$, and Fubini and dominated convergence give
\[
  \E\left|\int g\dd\mu_{n,\omega} - \int g\dd\mu_\infty\right|
  \le (2\pi)^{-d}\int_{\R^d}|\widehat{g}(\xi)|\,\E|\widehat{\mu}_{n,\omega}(-\xi) - \widehat{\mu}_\infty(-\xi)|\dd\xi \longrightarrow 0.
\]
Splitting $|f - g|$ into $\{|x|_\infty \le R\}$ and $\{|x|_\infty > R\}$ yields $\limsup_{n\to\infty}\E|\int f\dd\mu_{n,\omega} - \int f\dd\mu_\infty| \le 2\varepsilon + (2\|f\|_\infty + 1)2\varepsilon$. Sending $\varepsilon \downarrow 0$ proves \eqref{eq:quenched_weak}.
\end{proof}

\section{Fixed disorder: both spatial tails}\label{sec:fixed}

In this section we fix $\lambda\in(0,\lambda_d)$, where we take $\lambda_d$ no larger than the threshold in \cite[Theorem~1.1]{OAI}. Constants may depend on $\lambda$. For a compact interval $K \subset I_d$, define the displacement measure
\[
  \mathcal{P}_\eta(D) := \int_K \E\sum_{x \in D} \eta\bigl|G(E+i\eta)_{x0}\bigr|^2\dd E,
  \qquad D \subset \Z^d.
\]
We prove that there is little mass at distances much shorter or much longer than $\eta^{-1/2}$:
\begin{equation}\label{eq:bothfixed}
  \lim_{a\downarrow 0}\limsup_{\eta\downarrow 0}\,
  \mathcal{P}_\eta\bigl(\{x \in \Z^d : \sqrt{\eta}\,|x| \notin [a, 1/a]\}\bigr) = 0.
\end{equation}

\subsection{Recovery of the terminal sites}\label{sec:local_rec}

Use the torus $T_m$ and the event $\mathcal{S}$ of Proposition~\ref{prop:continuous_eta}. Throughout this section $B := \eta(H_m - E)^{-1}$ and $f_i(u) := u/(1 - iu)$ is the function $f_\zeta$ of Section~\ref{sec:boundedtransfer} at $\zeta = i$ (so $f_i(B) = \eta G^{(m)}(E + i\eta)$ yields scalar damping directly at fixed $\lambda$). Fix an integer $j > n_0$ and take $m$ large enough that $j \le \lfloor m/2\rfloor$. In the next lemma we express the value of a vector at a terminal site through its values at nearby active sites, up to a multiple of $(H_m-E)$. The set of sites at which this fails has a density that goes to zero as $j\to\infty$.

\begin{lemma}[Bounded-range local terminal recovery]\label{lem:local_rec}
On $\mathcal{S}$, for each fixed $j > n_0$ and all sufficiently large $m$ (with $j \le \lfloor m/2\rfloor$), there exist a coordinate projection $\Pi$ on $\ell^2(T_m)$, a linear map $L_j : \ell^2(A) \to \ell^2(T_m)$, and a matrix $J_j$ on $\ell^2(T_m)$ satisfying
\begin{equation}\label{eq:localrecovery}
  \Pi = L_j P + J_j(H_m - E), \qquad
  P L_j = I_A, \qquad
  \frac{\rank(I - \Pi)}{N} \le b_j, \qquad
  b_j \longrightarrow 0 \quad (j \to \infty).
\end{equation}
Both $L_j$ and $J_j$ have propagation range and operator norm at most $C_j$, independent of $m$ and $E \in K$ (a matrix has range at most $r$ if its entries vanish whenever $\dist(x,y) > r$).
\end{lemma}

We prove Lemma~\ref{lem:local_rec} in Appendix~\ref{app:tails}. Let $v$ be a vector on $T_m$ and $w := (H_m-E)v$. We solve the equation $((H_m-E)v)(x+e_1)=w(x+e_1)$ for the value $v(x)$ at a terminal site $x$. The other values of $v$ in this equation belong to sites with a larger first coordinate, and we repeat the step at those that are terminal. By \eqref{eq:terminalgeometry} we stay near $x$, and so after a bounded number of steps only active sites are left. We give up the terminal sites that are close to a site that becomes terminal after stage $j$, and their density goes to zero as $j\to\infty$.

\subsection{Approximation after the recovery}\label{sec:approxY}

On $\mathcal{S}$, set $Y_j := L_j B_A L_j^*$; on $\mathcal{S}^c$, set $Y_j := 0$.

\begin{lemma}[Vanishing Hilbert--Schmidt approximation error]\label{lem:approxY}
For fixed $\lambda \in (0,\lambda_d)$ and compact $K \subset I_d$,
\begin{equation}\label{eq:approxY}
  \lim_{j\to\infty}\limsup_{\eta\downarrow 0}
  \int_K \E\|f_i(B) - f_i(Y_j)\|_{\eta,2}^2\dd E = 0.
\end{equation}
\end{lemma}

We prove Lemma~\ref{lem:approxY} in Appendix~\ref{app:tails}. By \eqref{eq:localrecovery}, the matrix $Y_j$ differs from $\Pi B\Pi$ only by $O_j(\eta)$. The projection $I-\Pi$ has density at most $b_j$, and $\Im G^{(m)}(E+i\eta)_{xx}$ is uniformly integrable, since the spectrum in $I_d$ is purely absolutely continuous \cite[Theorem~1.1]{OAI}. So the sites outside $\Pi$ carry little weight if $j$ is large.

\subsection{Two estimates for the active matrix \texorpdfstring{$S$}{S}}\label{sec:active_est}

\begin{lemma}[Active far- and near-tail bounds]\label{lem:active_tails}
On $\mathcal{S}$, with $S = \eta g$ on $\ell^2(A)$:
\begin{enumerate}
  \item \emph{Far tail:}
  \begin{equation}\label{eq:activefar}
    \frac{1}{N\eta}\sum_{x, y \in A} \dist(x,y)^2\,|S_{xy}|^2 \le \frac{C_\lambda}{\eta}.
  \end{equation}
  \item \emph{Near tail:} For every torus cube $Q \subset T_m$ of side $1 \le r \le L/2$,
  \begin{equation}\label{eq:activenear}
    \frac{1}{\eta}\sum_{x, y \in A \cap Q} |S_{xy}|^2 \le C\,r^d\bigl(\eta^\kappa + \eta r^2 + r^d/N\bigr).
  \end{equation}
\end{enumerate}
\end{lemma}

We prove Lemma~\ref{lem:active_tails} in Appendix~\ref{app:tails}. For~(1) we test the Ward Laplacian $\mathcal{D}$ on the slowly varying phases $\exp(2\pi i x_l/L)$ and use the lower bound \eqref{eq:lowX} on its inverse. For~(2) we test $\mathcal{D}$ on the indicator function of the cube $Q$ and use the sharp upper bound \eqref{eq:sharpX}.

\subsection{Proof of Theorem~\ref*{thm:fixed_lambda}(1)}\label{sec:change_damping}

\begin{proposition}[Both fixed-disorder spatial tails]\label{prop:bothfixed}
For every fixed $\lambda \in (0,\lambda_d)$ and compact $K \subset I_d$, \eqref{eq:bothfixed} holds. Consequently, \eqref{eq:abel_quant} and \eqref{eq:cesaro_quant} hold for every nonzero $F \in C_c^\infty(I_d)$, which is Theorem~\ref{thm:fixed_lambda}(1).
\end{proposition}

We prove Proposition~\ref{prop:bothfixed} in Appendix~\ref{app:tails}. By Lemma~\ref{lem:approxY} it is enough to bound the tails of $f_i(Y_j)$ for a large fixed $j$. We have $f_i(Y_j)=L_j\widetilde{S}L_j^*$, where $\widetilde{S}$ is the matrix $S$ with the damping $R$ replaced by $iL_j^*L_j$, and $L_j$ has bounded range. For the far tail we compare $\widetilde{S}$ with $S$ by the resolvent identity and use \eqref{eq:activefar}. For the near tail we split $f_i(Y_j)$ according to $|Y_j|\le h$ and $|Y_j|>h$. After an integration over $E$, the first part is small if $h$ is small. We control the second part by its imaginary part, which is bounded in terms of $\Im S$, and we use \eqref{eq:activenear}. This proves \eqref{eq:bothfixed}. We pass to \eqref{eq:abel_quant} by Lemma~\ref{lem:plancherel}, and to \eqref{eq:cesaro_quant} since the weight of the Ces\`aro average is at most a constant times that of the Abel average.

\section{Fixed disorder at a fixed time}\label{sec:fixed_det}

We now prove Theorem~\ref{thm:fixed_lambda}(2) from Proposition~\ref{prop:bothfixed} and the subadditivity in Lemma~\ref{lem:subadd}.

\begin{proof}[Proof of Theorem~\ref{thm:fixed_lambda}(2)]
Fix $\lambda \in (0,\lambda_d)$ and nonzero $F \in C_c^\infty(I_d)$, with $m_\lambda = \E\|F(H)e_0\|_2^2 > 0$.

\emph{Upper tightness.} By Lemma~\ref{lem:mass_comm}(2) and Minkowski's inequality,
\[
  2 m_\lambda\bigl(1 - \Re\widehat{\bar{\mu}}_T(k)\bigr)
  = \E\|(W_k - I) U_T F(H) e_0\|_2^2
  \le 2\psi_k(T)^2 + 2(C_F^{(2)}|k|)^2.
\]
Applying Lemma~\ref{lem:subadd}(5) at $h = T$ and $\eta = 1/(2T)$, and squaring via $(A + B)^2 \le 2A^2 + 2B^2$, yields
\begin{equation}\label{eq:det_upper_sub}
  1 - \Re\widehat{\bar{\mu}}_T(k)
  \le 32e^2\bigl(1 - \Re\widehat{\nu}_{1/(2T)}(k)\bigr) + C_{F,\lambda}|k|^2.
\end{equation}
Notice that \eqref{eq:abel_quant} implies $\Theta(\kappa) := \limsup_{\eta\downarrow 0}\sup_{|k| \le \kappa\sqrt{\eta}}(1 - \Re\widehat{\nu}_\eta(k))^{1/2} \to 0$ as $\kappa \downarrow 0$: indeed, for any $R > 0$ and $|k| \le \kappa\sqrt{\eta}$,
\[
  1 - \Re\widehat{\nu}_\eta(k)
  \le \frac{1}{2}\kappa^2 R^2 + 2\,\nu_\eta\bigl(\{|x| > R\eta^{-1/2}\}\bigr),
\]
so taking $\limsup_{\eta\downarrow 0}$, then $\kappa \downarrow 0$, then $R \to \infty$ gives $\lim_{\kappa\downarrow 0}\Theta(\kappa) = 0$. Inserting \eqref{eq:det_upper_sub} in the truncation bound \eqref{eq:truncation} for $\bar{\mu}_T$ at scale $R\sqrt{T}$ (where $|\theta| \le 2/(R\sqrt{T}) = (2\sqrt{2}/R)\sqrt{1/(2T)}$) yields
\[
  \lim_{R\to\infty}\limsup_{T\to\infty}\,\bar{\mu}_T\bigl(\{|x|_\infty > R\sqrt{T}\}\bigr) = 0.
\]

\emph{Positive diffusive fraction.} It suffices to find $c_1 > 0$ and $\beta_0 > 0$ with $\liminf_{T\to\infty}\bar{\mu}_T(\{|x|_\infty \ge c_1\sqrt{T}\}) \ge \beta_0$; choosing $C_1$ so that $\limsup_{T\to\infty}\bar{\mu}_T(\{|x|_\infty > C_1\sqrt{T}\}) \le \beta_0/4$ then yields $\bar{\mu}_T(\{c_1\sqrt{T} \le |x|_\infty \le C_1\sqrt{T}\}) \ge \beta_0/4$ for all sufficiently large $T$.

Suppose toward a contradiction that no such $(c_1,\beta_0)$ exists. By diagonal extraction, there is a sequence $T_n \to \infty$ such that $\bar{\mu}_{T_n}(\{|x|_\infty \ge \delta\sqrt{T_n}\}) \to 0$ for every fixed $\delta > 0$. Consequently, for every fixed $K_0 > 0$,
\[
  \sup_{|w| \le K_0} \bigl(1 - \Re\widehat{\bar{\mu}}_{T_n}(w/\sqrt{T_n})\bigr) \longrightarrow 0,
  \qquad\text{hence}\qquad
  \sup_{|w| \le K_0} \psi_{w/\sqrt{T_n}}(T_n) \longrightarrow 0 \qquad (n \to \infty).
\]
By \eqref{eq:abel_quant} (noting $\{|x|_\infty \le r_0\eta^{-1/2}\} \subset \{|x| \le \sqrt{d}\,r_0\eta^{-1/2}\}$), choose $r_0 > 0$ small enough that $\limsup_{\eta\downarrow 0}\nu_\eta(\{|x|_\infty \le r_0\eta^{-1/2}\}) \le 1/16$, so that $\nu_\eta(\{|x|_\infty \le r_0\eta^{-1/2}\}) \le 1/8$ for all sufficiently small $\eta > 0$. Set $K := 2/r_0$. For any $x$ with $|x|_\infty > r_0\eta^{-1/2}$, at least one coordinate has $|x_j| > r_0\eta^{-1/2}$, for which $\frac{1}{2K\sqrt{\eta}}\int_{-K\sqrt{\eta}}^{K\sqrt{\eta}}(1-\cos(\theta x_j))\dd\theta \ge 1 - (Kr_0)^{-1} = 1/2$. Averaging over $j = 1,\dots,d$ gives, for all sufficiently small $\eta > 0$,
\[
  \frac{1}{d}\sum_{j=1}^d \frac{1}{2K\sqrt{\eta}}\int_{-K\sqrt{\eta}}^{K\sqrt{\eta}}\bigl(1 - \Re\widehat{\nu}_\eta(\theta e_j)\bigr)\dd\theta
  \ge \frac{1}{2d}\Bigl(1 - \nu_\eta(\{|x|_\infty \le r_0\eta^{-1/2}\})\Bigr)
  \ge \frac{7}{16 d}.
\]
Thus for each small $\eta > 0$ there exist $j \in \{1,\dots,d\}$ and $\theta \in [-K\sqrt{\eta}, K\sqrt{\eta}]$ with $1 - \Re\widehat{\nu}_\eta(\theta e_j) \ge 7/(16d)$.

Now we choose integers $M_1, M_2 \ge 1$ such that $2 e^{-2M_1} < 1/(8d)$ and $32e^2\,\Theta(\sqrt{2}K/\sqrt{M_2})^2 < 1/(8d)$. Set $\eta_n := 1/(M_2T_n)$, and pick $k_n = \theta_n e_{j_n}$ with $|k_n| \le K\sqrt{\eta_n} = K/\sqrt{M_2T_n}$ and $1 - \Re\widehat{\nu}_{\eta_n}(k_n) \ge 7/(16d)$. We write any time $s \in [0, M_1M_2T_n]$ as $s = bT_n + u$ with an integer $0 \le b < M_1M_2$ and $u \in [0, T_n]$. By Lemma~\ref{lem:subadd}(2), and by Lemma~\ref{lem:subadd}(5) at $h = T_n$ and $\tilde{\eta}_n = 1/(2T_n)$ (where $|k_n| \le (\sqrt{2}K/\sqrt{M_2})\sqrt{\tilde{\eta}_n}$), we have
\[
  \psi_{k_n}(s) \le M_1M_2\,\psi_{k_n}(T_n) + \sup_{0 \le u \le T_n}\psi_{k_n}(u),
  \qquad
  \limsup_{n\to\infty}\sup_{0 \le s \le M_1M_2T_n} \bigl(1 - \Re\widehat{\bar{\mu}}_s(k_n)\bigr)
  \le 32e^2\,\Theta\Bigl(\frac{\sqrt{2}K}{\sqrt{M_2}}\Bigr)^2.
\]
We integrate against $2\eta_n e^{-2\eta_n s}\dd s$ on $[0, M_1M_2T_n]$, and on $(M_1M_2T_n, \infty)$, which has mass $e^{-2M_1}$, we use $1 - \Re\widehat{\bar{\mu}}_s \le 2$. This yields
\[
  \frac{7}{16d} \le \limsup_{n\to\infty}\bigl(1 - \Re\widehat{\nu}_{\eta_n}(k_n)\bigr)
  \le 32e^2\,\Theta\Bigl(\frac{\sqrt{2}K}{\sqrt{M_2}}\Bigr)^2 + 2e^{-2M_1}
  < \frac{4}{16d},
\]
a contradiction. Finally, the linear mean-square displacement lower bound follows immediately:
\[
  \frac{1}{m_\lambda}\,\E\langle U_T F(H) e_0, |X|^2 U_T F(H) e_0\rangle
  = \sum_{x \in \Z^d}|x|^2\,\bar{\mu}_T(\{x\}) \ge c_0 c_1^2\,T. \qedhere
\]
\end{proof}

Simon's Problem~3 is about a particle that starts at one site, with no restriction on its energy. We now show that the linear lower bound holds for this particle as well.

\begin{corollary}[Linear lower bound for a point source]\label{cor:simon}
Fix $d\ge3$ and $\lambda\in(0,\lambda_d)$. There are constants $c>0$ and $T_0<\infty$, depending on $d$ and $\lambda$, such that for every $T\ge T_0$,
\[
  \E\sum_{x\in\Z^d}|x|^2\,\bigl|\langle e_x, e^{-iTH_{\lambda,\omega}}e_0\rangle\bigr|^2 \ \ge\ c\,T .
\]
\end{corollary}

\begin{proof}
Fix a nonzero $F\in C_c^\infty(I_d)$ and a direction $l$, and let $\mathcal{K} := [X_l,U_T]$. Since $\|[X_l,H]\|_{\mathrm{op}}\le2$, Duhamel's formula yields $\|\mathcal{K}\|_{\mathrm{op}}\le 2T$, and by Fourier inversion as in Lemma~\ref{lem:mass_comm}(2) we have $\|[X_l,F(H)]\|_{\mathrm{op}}\le C_F := 2C_F^{(1)}$. Since $X_le_0=0$, we have
\[
  \mathcal{K}e_0 = X_lU_Te_0, \qquad
  \mathcal{K}F(H)e_0 = X_lU_TF(H)e_0 - U_T[X_l,F(H)]e_0 .
\]
The operators $\mathcal{K}$ and $F(H)$ are bounded and covariant, and $\mathcal{T}(B^*B)=\mathcal{T}(BB^*)$ for every bounded covariant $B$, by the shift used in the proof of Lemma~\ref{lem:subadd}(1). Hence
\[
  \E\|\mathcal{K}F(H)e_0\|_2^2 = \mathcal{T}\bigl(\mathcal{K}F(H)F(H)^*\mathcal{K}^*\bigr)
  \le \|F\|_\infty^2\,\mathcal{T}(\mathcal{K}\mathcal{K}^*) = \|F\|_\infty^2\,\E\|\mathcal{K}e_0\|_2^2 .
\]
By Minkowski's inequality in $L^2(\P;\ell^2(\Z^d))$ and $(\alpha+\beta)^2\le2\alpha^2+2\beta^2$, we obtain
\[
  \E\|X_lU_TF(H)e_0\|_2^2 \le 2\|F\|_\infty^2\,\E\|X_lU_Te_0\|_2^2 + 2C_F^2 .
\]
We sum over $l=1,\dots,d$. By Theorem~\ref{thm:fixed_lambda}(2), the left-hand side is at least $m_\lambda c_0c_1^2\,T$ for all large $T$, and the claim follows.
\end{proof}

\section{Conductivity and zero Drude weight}\label{sec:kubo}

We now prove Theorem~\ref{thm:fixed_lambda}(3), that is, the lower bound \eqref{eq:kubo_main} for the conductivity and the zero Drude weight \eqref{eq:zero_drude_main}.

\begin{proof}[Proof of Theorem~\ref{thm:fixed_lambda}(3)]
\emph{Step 1 (Uniform positive conductivity lower bound).}
Fix $l \in \{1,\dots,d\}$, $E \in I_d$, and small $\lambda \in (0,\lambda_d)$, $\eta \in (0, s_{n_0}/3]$. Set $z_0 := E + \eta r_{\mathrm{free}}(E)$, $z := E + i\eta$, and $k := \lambda\sqrt{\eta}\,e_l$. By Proposition~\ref{prop:row_accuracy}(2) (with $\alpha = 2 p_{\mathrm{free}}(E)$, $\xi = e_l$, applied at both $0$ and $k$), uniformly over $E \in I_d$ as $\lambda \downarrow 0$ and $\eta/\lambda^2 \to 0$:
\begin{equation}\label{eq:phasesignal}
  \begin{aligned}
  \eta\,\E\sum_{x \in \Z^d}|e^{ik\cdot x} - 1|^2\,|G(z_0)_{x0}|^2
  &= 2\Bigl(1 - \frac{1}{1 + \beta_l(E)}\Bigr) + o(1),\\
  \beta_l(E) &:= \frac{D_0(E)}{2 p_{\mathrm{free}}(E)} = \frac{3\langle v_l(q)^2\rangle_{S_E}}{4 p_{\mathrm{free}}(E)^2},
  \end{aligned}
\end{equation}
using $\langle |v|^2\rangle_{S_E}/d = \langle v_l^2\rangle_{S_E}$ by cubic symmetry. Because $I_d$ has compact closure inside the regular shell window of \cite[Lemma~3.5]{OAI} (away from the band minimum $-2d$), both $2p_{\mathrm{free}}(E)$ and $\beta_l(E)$ lie in compact subintervals of $(0,\infty)$ on $\overline{I_d}$, and every error term entering \eqref{eq:phasesignal} ($\varepsilon_{\mathrm{form}}$, $\delta_T$, $\omega_r$, the transfer error \eqref{eq:rowtransfer}, and the Taylor remainder $O(|k|/\gamma_{\mathrm{init}}) = O(\sqrt{\eta}/\lambda)$) is bounded by $o_\lambda(1) + o_{\eta/\lambda^2}(1)$ uniformly in $E \in I_d$. Thus there exist $\lambda_d' \in (0,\lambda_d]$, $c_* > 0$ (depending only on $d$), and for each fixed $\lambda \in (0,\lambda_d')$ a threshold $\eta_0(\lambda) > 0$ (independent of $E \in I_d$) such that for every $E \in I_d$ and every $\eta \in (0,\eta_0(\lambda)]$, the left-hand side of \eqref{eq:phasesignal} is at least $c_*$. We decrease the threshold $\lambda_d$ of Theorem~\ref{thm:fixed_lambda} to $\lambda_d'$, so that all three parts of Theorem~\ref{thm:fixed_lambda} hold on $(0,\lambda_d)$.

To shift the complex parameter from $z_0$ to $z = E + i\eta$, set $B_z := I + (z_0 - z)G(z_0)$. By the resolvent identity, $G(z_0) = B_z G(z) = G(z) B_z$, and therefore
\[
  [W_k, G(z_0)] = -G(z_0)[W_k, H]G(z_0) = -B_z G(z)[W_k, H]G(z) B_z = B_z [W_k, G(z)] B_z.
\]
The operator $B_z$ is covariant with $\|B_z\|_{\mathrm{op}} \le 1 + |r_{\mathrm{free}}(E) - i|/p_{\mathrm{free}}(E) \le C_d$ uniformly on $I_d$. Multiplying on the left by $W_k^*$, all three operators $W_k^* B_z W_k$, $W_k^*[W_k, G(z)]$, and $B_z$ are translation-covariant, and $\|W_k^* B_z W_k\|_{\mathrm{op}} = \|B_z\|_{\mathrm{op}} \le C_d$. By tracial cyclicity ($\mathcal{T}(A^*A) = \mathcal{T}(AA^*)$ for bounded covariant $A$),
\[
  \E\|[W_k, G(z_0)]e_0\|_2^2
  = \mathcal{T}\bigl((W_k^*[W_k,G(z_0)])^*(W_k^*[W_k,G(z_0)])\bigr)
  \le \|B_z\|_{\mathrm{op}}^4\,\E\|[W_k, G(z)]e_0\|_2^2.
\]
Using $([W_k, G(z)]e_0)(x) = (e^{ik\cdot x} - 1)G(z)_{x0}$ and $|e^{ik\cdot x} - 1| \le |k_l x_l| = \lambda\sqrt{\eta}\,|x_l|$, we obtain
\[
  0 < c_* \le C_d^4\,\eta\,\E\|[W_k, G(z)]e_0\|_2^2
  \le C_d^4\,\lambda^2\eta^2\,\E\|[X_l, G(z)]e_0\|_2^2
  = C_d^4\,\lambda^2\eta^2\,\mathcal{T}\bigl([X_l, G(z)]^*[X_l, G(z)]\bigr).
\]
Here $[X_l, G(z)] = -G(z)[X_l, H]G(z) = -i G(z) v_l G(z)$ (this follows for $\eta > 0$ by differentiating the norm-smooth conjugate $e^{is X_l} G(z) e^{-is X_l}$ at $s = 0$). Using $\eta G(z)^* G(z) = \eta G(z) G(z)^* = \Im G(z)$ and tracial cyclicity gives
\[
  \eta^2\,\mathcal{T}\bigl([X_l, G(z)]^*[X_l, G(z)]\bigr)
  = \mathcal{T}\bigl(v_l\,\Im G(z)\,v_l\,\Im G(z)\bigr) = \pi\,\sigma_{\eta,l}(E),
\]
proving \eqref{eq:kubo_main} with $c_d = c_* / (\pi C_d^4) > 0$.

\emph{Step 2 (Zero Drude weight).}
Consider the Hilbert-space completion $\mathcal{H}_{\mathcal{T}}$ of bounded covariant operators under $\|A\|_{2,\mathcal{T}}^2 := \mathcal{T}(A^*A)$. By tracial cyclicity, left multiplication $A \mapsto HA$ and right multiplication $A \mapsto AH$ are commuting bounded self-adjoint operators on $\mathcal{H}_{\mathcal{T}}$, and $\mathfrak{m}_l$ is their joint spectral measure at the vector $v_l \in \mathcal{H}_{\mathcal{T}}$. For any $F \in C_c^\infty(I_d)$, differentiating $e^{isH} X_l e^{-isH}$ gives $e^{itH}X_l e^{-itH} - X_l = \int_0^t e^{isH} v_l e^{-isH}\dd s$, hence $[X_l, U_t] = U_t \int_0^t e^{isH} v_l e^{-isH}\dd s$, so the joint spectral theorem yields
\begin{equation}\label{eq:drude_spec}
  \frac{\|[X_l, U_t]F(H)\|_{2,\mathcal{T}}^2}{t^2}
  = \int_{\R^2} |F(b)|^2 \left|\int_0^1 e^{ist(a-b)}\dd s\right|^2 \dd\mathfrak{m}_l(a,b)
  \longrightarrow \int_{a=b}|F(b)|^2\dd\mathfrak{m}_l(a,b)
\end{equation}
as $t \to \infty$ by dominated convergence. Since $X_l e_0 = 0$, $[X_l, U_t F(H)]e_0 = X_l U_t F(H) e_0$, while $\|[X_l, U_t]\|_{\mathrm{op}} \le C|t|$ and $\|[X_l, F(H)]\|_{\mathrm{op}} < \infty$ (from Fourier inversion as in Lemma~\ref{lem:mass_comm}(2)); hence the left-hand side of \eqref{eq:drude_spec} differs by $O(t^{-1})$ from $t^{-2}\E\|X_l U_t F(H) e_0\|_2^2$.

Moreover, differentiating $e^{isX_l} U_t e^{-isX_l}$ twice at $s = 0$ bounds the double commutator by $\|[X_l, [X_l, U_t]]\|_{\mathrm{op}} \le C(|t| + t^2)$, and Fourier inversion bounds the first two $X_l$-commutators of $F(H)$, yielding the deterministic fourth-moment bound
\[
  \E\|X_l^2 U_t F(H) e_0\|_2^2 \le C_F(1 + |t|)^4.
\]
For any $R > 0$ and $T \ge 1$, we split the Ces\`aro average of $t^{-2}\E\|X_l U_t F(H) e_0\|_2^2$ on $[T, 2T]$ into $\{|x| \le R\sqrt{2T}\}$ and $\{|x| > R\sqrt{2T}\}$. The inner part contributes at most $2 R^2 m_\lambda / T$, and by the Cauchy--Schwarz inequality the outer part is at most
\[
  \left(\frac{1}{T}\int_T^{2T}\frac{1}{t^4}\,\E\|X_l^2 U_t F(H) e_0\|_2^2\dd t\right)^{1/2}
  \left(\frac{1}{T}\int_T^{2T}\E\sum_{|x| > R\sqrt{2T}} |(U_t F(H) e_0)(x)|^2\dd t\right)^{1/2}.
\]
The first factor is uniformly bounded by $C_F'$, and the second is bounded by $\sqrt{2 m_\lambda}\,\bar{\mu}^{\mathrm{Ces}}_{2T}(\{|x| > R\sqrt{2T}\})^{1/2}$. We let $T \to \infty$ and then $R \to \infty$, and by \eqref{eq:cesaro_quant} the $[T,2T]$ average tends to $0$. Since the limit \eqref{eq:drude_spec} exists, it must equal $0$. We exhaust $I_d$ by smooth compactly supported filters $F \in C_c^\infty(I_d)$ and obtain \eqref{eq:zero_drude_main}.
\end{proof}

\section{Discussion}\label{sec:discussion}

The proofs of diffusion for the lattice Anderson model in \cite{BDH25,ESY08b,FW26} stop at a fixed power of $1/\lambda$. The multiscale construction of \cite{OAI} has no such limit, and with it we have followed the packet to arbitrarily long times. At times beyond $\lambda^{-4}$, corrections to the diffusion equation were expected \cite{ESY08a}. By Theorem~\ref{thm:quenched_heat} there are none to leading order in the law of the position as $\lambda\to0$, if we sort the packet by the energy of the full operator $H$ and stay in the band $I_d$.

At fixed disorder, however, our method does not identify the diffusion constant. In Lemma~\ref{lem:telescope}(1) we compare the damped resolvent with the explicit walk up to a relative error $O(\lambda^{0.20\delta})$, which comes from the first stages of the construction. This is enough for Theorem~\ref{thm:quenched_heat}, where $\lambda\to0$. At fixed $\lambda$ our bound on the error does not vanish as $T\to\infty$, and so in Theorem~\ref{thm:fixed_lambda} we have the order $\sqrt T$ and no constant.

We expect that the constant exists. In Theorem~\ref{thm:quenched_heat} the times $T_n$ may grow as fast as we like. Hence, if for a fixed filter $F$ and each fixed $\lambda$ the law of $\lambda x/\sqrt T$ under $\bar\mu_T$ has a limit as $T\to\infty$, then these limits converge to $\mu_\infty$ as $\lambda\to0$. This suggests the following statement, in which $\rho_\lambda$ denotes the density of states of $H_{\lambda,\omega}$.

\begin{conjecture}[Diffusion at fixed disorder]\label{conj:fixed}
Let $d\ge3$. For every sufficiently small fixed $\lambda>0$ the density of states $\rho_\lambda$ is continuous on $I_d$, and there is a continuous function $E\mapsto D(E,\lambda)>0$ on $I_d$ such that, for every nonzero $F\in C_c^\infty(I_d)$, the law of $x/\sqrt T$ under $\bar\mu_T$ converges weakly as $T\to\infty$ to the mixture of the Gaussians with covariance $2D(E,\lambda)I$ and weights $m_\lambda^{-1}|F(E)|^2\rho_\lambda(E)\dd E$, and
\[
  \lim_{T\to\infty}\frac1T\sum_{x\in\Z^d}|x|^2\,\bar\mu_T(\{x\})
  =\frac{2d}{m_\lambda}\int_{I_d}|F(E)|^2\rho_\lambda(E)D(E,\lambda)\dd E .
\]
\end{conjecture}

If Conjecture~\ref{conj:fixed} holds, then $\lambda^2D(E,\lambda)\to D_0(E)$ as $\lambda\downarrow0$, uniformly on $I_d$. To see this, we fix $\lambda$ and let $\eta\to0$ in the Abel averages of the characteristic function at the frequency $k=\lambda\xi\sqrt{2\eta/\alpha}$, and we compare the result with \eqref{eq:phys_row_L1}, which is uniform in the energy.

The second claim of the conjecture is Simon's Problem~3 for packets with energies in the band, in the average over the disorder. By Theorem~\ref{thm:fixed_lambda}(2) we have a lower bound of the right order, but an upper bound of order $T$, as in \cite[Problem~12B]{Sim84}, is missing, since a small part of the mass could travel much farther than $\sqrt T$. The existence of the limit is open as well.

The Einstein relation says that the conductivity is the density of states times the diffusion constant \cite[Section~1]{SB98}. For the linear Boltzmann equation this product is $\rho_0(E)D_0(E)\lambda^{-2}$, and the lower bound \eqref{eq:kubo_main} has the same power of $\lambda$.

\begin{conjecture}[Einstein relation]\label{conj:einstein}
Let $d\ge3$ and let $\lambda>0$ be sufficiently small. With $D(E,\lambda)$ as in Conjecture~\ref{conj:fixed}, for every $E\in I_d$ and every direction $l$,
\[
  \lim_{\eta\downarrow0}\sigma_{\eta,l}(E)=\rho_\lambda(E)\,D(E,\lambda).
\]
\end{conjecture}

The new content here is the limit at each single energy. After an average over the energy with the weight $|F(E)|^2$, the relation follows from the second claim of Conjecture~\ref{conj:fixed}. Indeed, by \eqref{eq:zero_drude_main} both $\int|F(E)|^2\sigma_{\eta,l}(E)\dd E$ and $\eta$ times the Abel average, at rate $2\eta$, of $\E\|X_lU_tF(H)e_0\|_2^2$ are equal, up to errors that vanish as $\eta\downarrow0$, to
\[
  \int_{\R^2}\frac{2\eta\,|F(b)|^2}{(a-b)^2+4\eta^2}\dd\mathfrak{m}_l(a,b).
\]

\begin{openquestion}[Other energies]\label{oq:energies}
Does Theorem~\ref{thm:quenched_heat} hold for every nonzero filter $F\in C_c^\infty((-2d,2d))$, with the integrals in \eqref{eq:mu_inf} taken over $(-2d,2d)$?
\end{openquestion}

For filters in the reflected band $-I_d$ near the top of the free spectrum the answer is yes, since conjugation by the sign $(-1)^{x_1+\dots+x_d}$ takes $H_{\lambda,\omega}$ to $-H_{\lambda,-\omega}$, and $-\omega$ has the same law as $\omega$. For Gaussian disorder and a point source, \cite{FW26} proves the limit law with no restriction on the energy, up to any fixed power of $1/\lambda$. For uniform disorder and the other energies we do not know the answer. We work in $I_d$ because the construction of \cite{OAI} is carried out there, close to the bottom of the free spectrum, where the energy shells are convex.

\appendix

\section{Proofs of Proposition~\ref*{prop:continuous_eta}, Lemma~\ref*{lem:first_exposure}, and Proposition~\ref*{prop:joint_transfer}}\label{app:certificate}

In Table~\ref{tab:certificate} we show where each conclusion of Proposition~\ref{prop:continuous_eta} comes from. In \cite{OAI} the lag is the difference between $\diag(g)$ and $r$, the reset is the change of $r$ at the end of a stage that brings the lag back to zero, and the monitoring neighborhood of a tile is the region in which the bounds are tested.

\begin{table}[ht]
\centering
\caption{The conclusions of Proposition~\ref{prop:continuous_eta}, their sources in \cite{OAI}, and what we have to check.}
\label{tab:certificate}
\small
\renewcommand{\arraystretch}{1.15}
\begin{tabular}{@{} >{\raggedright\arraybackslash}p{4.6cm} >{\raggedright\arraybackslash}p{4.6cm} >{\raggedright\arraybackslash}p{5.9cm} @{}}
\toprule
Conclusion & Source in \cite{OAI} & What we check \\
\midrule
(1) bounds on $r$, $p$, $q$ & Propositions~5.8 and~7.5 & the last scale ratio $\eta/t_m$ lies in $[1/4,4/7]$ \\
(2) bounds on $\mathcal{X}$ & (7), Propositions~5.8 and~7.5 & the same, at the last scale \\
(3) affine change of $\mathcal{X}$ & Propositions~5.8, 7.3, 7.4 & all scale ratios lie in $[0.25,0.625]$ \\
(4) number and geometry of the terminal sites & Lemma~7.2 and its proof & $\eta/t_j\le Ct_j$ at the clearing stages; no clearings if $m<4n_0$ \\
(5) failure probability & Proposition~8.1, (155), (162)--(164) & the stronger form $\exp(-4^{bm})$; a union bound if $m<4n_0$ \\
\bottomrule
\end{tabular}
\end{table}

\begin{proof}[Proof of Proposition~\ref{prop:continuous_eta}]
We go through the construction of \cite[Sections~2--8]{OAI} with the damping $\eta$ of \eqref{eq:eta_schedule}. In \cite[Proposition~2.1]{OAI} we have $\eta = s_m$ and $m \ge 4n_0$, and only some of the conclusions above are stated. All $s_j$ and the binary filtration of \cite[Lemma~2.2]{OAI} are unchanged, and $4^{-j}/4 < t_j \le (7/3)4^{-j}$. In the initialization \cite[Proposition~3.6]{OAI}, the grid estimates use $L \ge 4^{20n_0}$ and $t_{n_0} \asymp 4^{-n_0}$, and they hold uniformly on the closed band $\overline{I_d}$, which lies strictly inside the regular shell window of \cite[Lemma~3.5]{OAI}. Thus the error \cite[(17)]{OAI} remains $O(t_{n_0}^{18})$, the diameter of the mesh cells of the grid remains $o(t_{n_0})$, the lower bound \cite[(24)]{OAI} for the normalized shell count holds uniformly, and \cite[(15)]{OAI} holds with the free fixed point $r_{\mathrm{init}} = r_{\mathrm{init}}(E,\lambda,\eta)$ at scale $t_{n_0}$.

In each ordinary one-digit sweep $j \to j+1$ (\cite[Section~4.1]{OAI}), we have $j < m$, hence $s_j \ge 4 s_m$ and $\eta/s_j \le \eta/(4s_m) \le 1/3$, so
\[
  \theta_j = \frac{s_j/4 + \eta}{s_j + \eta} = \frac{1/4 + \eta/s_j}{1 + \eta/s_j} \in \Bigl[\frac{1}{4},\,\frac{7}{16}\Bigr].
\]
At $j = m$, there is only the whole-suffix residual sweep, with
\[
  \theta_{\mathrm{fin}} = \frac{\eta}{t_m} = \frac{\eta/s_m}{1+\eta/s_m} \in \Bigl[\frac{1}{4},\,\frac{4}{7}\Bigr].
\]
Both ranges are contained in $[0.25, 0.625]$. At every step the increment of the physical potential has conditional mean zero, variance $(1-\theta)t$, and modulus at most $\sqrt{3(1-\theta)t}$, where we use $s_m = (1-\theta_{\mathrm{fin}})t_m$ at the final step. If we divide it by $\sqrt{1-\theta}$, we recover \cite[(33), Proposition~5.8]{OAI} under the unchanged conditional law of \cite[Lemma~2.2]{OAI}, and after the removal of $(1-\theta)tR$ the damping is $\theta tR$. The tile side $4^{6j}$ still divides $L$, and the monitoring neighborhoods fit, since $t_j^{-1} \asymp 4^j$.

For $m \ge 4n_0$, keep the clearing schedule through $J = \lfloor m/2\rfloor$. At every clearing stage $j \le J$ we have
\[
  \frac{\eta}{t_j} \le \frac{\eta}{s_m}\cdot\frac{s_m}{s_j} \le \frac43\,4^{-(m-j)} \le \frac43\,4^{-j} \le \frac{16}3\,t_j ,
\]
since $j\le m/2$, and the variance of the remaining potential is $t_j - \eta$, in agreement with \cite[(89), (94), Proposition~6.6]{OAI}. The geometry in \cite[Lemmas~7.1--7.2]{OAI} uses $R_j = 4^{8j}$, $\ell_j = 4^{4j}$, and $t_j \asymp 4^{-j}$. New groups have size at most $C t_j^{-1-0.46\delta}$, separation at least $R_j - 2\ell_j$, and halo radius $O(t_j^{-\nu}R_j)$ ($\nu = 10^{-5}\delta/d$), and so we obtain \eqref{eq:terminalgeometry}. For the packing bound, the clusters treated at stage $l$ are more than $R_l$ apart, so there are at most $CN/R_l^d$ of them, and each successful clearing makes at most $Ct_l^{-1-0.46\delta}$ sites terminal. Hence the fraction of sites deleted at stage $l$ is at most $C4^{-8dl}\,4^{(1+0.46\delta)l}$. Summing over $l>n_0$ and using $4^{-n_0}<4\lambda^2/3$, we obtain \eqref{eq:deltaT}.

The deterministic induction of \cite[Proposition~7.5]{OAI} goes through unchanged. From \cite[Proposition~5.8]{OAI} we have \eqref{eq:affineX} and the bounds \cite[(129)]{OAI} on the lag and on the fourth powers of the rows. During the clearings $r$ is fixed (\cite[Section~2.3]{OAI}; for the normalization see \cite[Section~4.1, (27)--(28)]{OAI}). Each successful clearing uses \cite[Proposition~6.6, Lemma~6.1, Corollary~6.3]{OAI}, and by \cite[Proposition~7.3, (136)]{OAI} all clearings of one stage together change the inverse form by a single factor $1 + O(t^{0.10\delta})$, uniformly in their number. A failed trial restores the previous matrices. At the end of the stage we reset $r$ as in \cite[Lemma~5.2, Proposition~7.4]{OAI}, and the reset has size $O(t^{0.35\delta})$ and changes the inverse form by a relative error of the same order. Since $\min_{\theta \in [0.25,0.625]}(\theta^\kappa - \theta) > 0$, $0.10\delta > \kappa$, and $\theta \le 0.625$, all comparison constants stay bounded, with summable relative errors $O(4^{-cn_0})$. Finally, we apply \cite[Proposition~5.8]{OAI} to the final residual sweep (without reset) and obtain \eqref{eq:lowX}--\eqref{eq:sharpX} and $\max_i |q_i - p_i| \le C\eta^{0.42\delta}$.

For \eqref{eq:failure}, the conditional bounds \cite[(155)]{OAI} remain $\le \exp(-4^{cj})$ after decreasing $c > 0$. The witness estimates of \cite[Proposition~8.1, (159)--(161)]{OAI} use only these bounds, the size cutoff $t_j^{-\nu}$, the support bound $C4^{(8+\nu)j}$, and the room $4^{10J} \ll L$. By these estimates, each site is pending after stage $j \le J$ with probability at most $\exp(-4^{c_h j})$. We keep the stretched exponential that is displayed in \cite[(162)--(164)]{OAI} and do not relax it to $e^{-m}$. In this way we obtain $\P(\mathcal{S}^c) \le \exp(-4^{bm})$ for $m \ge 4n_0$ after reducing $b > 0$. When $n_0 \le m < 4n_0$, we omit all clearings (so $A = T_m$, $\delta_T = 0$) and abort on any first-trial failure. By a union bound over tiles and stages, the failure probability is at most $C(m+1)4^{20dm}\exp(-4^{cn_0}) \le \exp(-4^{bm})$ for any $0 < b \le c/8$ and sufficiently large $n_0$ (since $4^{bm} \le 4^{4bn_0} \le 4^{(c/2)n_0}$). In this range we need only the initialization \cite[Proposition~3.6]{OAI}, for which $L\ge4^{20n_0}$ is enough, the estimates of \cite[Proposition~5.8, Lemma~5.2, Proposition~7.4]{OAI}, and the induction of \cite[Proposition~7.5]{OAI} without clearings. None of them uses $m\ge4n_0$. They are uniform once $n_0$ is large, since all scales are $O(4^{-n_0})$ and, for every $j\le m$, the tiles of side $4^{6j}$ and their monitoring neighborhoods are much smaller than $L = 4^{20m}$. When $m = n_0$, the final residual sweep inserts the whole potential in one step, which \cite[Proposition~5.8]{OAI} allows.

For each fixed $E$, all principal submatrices of $H_m - E$ are almost surely invertible (\cite[Section~2.3]{OAI}), and for a fixed realization this fails for only finitely many $E$. The scalar fixed point (\cite[Proposition~3.6]{OAI}), the stopping tests (\cite[(75)--(76), (116)]{OAI}), the ridge choice (\cite[Section~6.4]{OAI}) and the stage-end reset (\cite[Proposition~7.4]{OAI}) are Borel operations, or limits of such operations, in $E$, the potentials and the auxiliary variables. With a default value on the exceptional set, the construction is therefore jointly measurable in these variables.
\end{proof}

\begin{proof}[Proof of Lemma~\ref{lem:first_exposure}]
If $n_0 \le m < 4n_0$, then $A = T_m$ on $\mathcal{S}$ and the left-hand side vanishes, so let $m \ge 4n_0$. We work in the retained-history filtration of \cite[Section~2.2]{OAI}, which records the revealed true digits and also the auxiliary signs and random orders used so far. For a fixed site $x \in T_m$, we stop at the first of the following two decisions, if either occurs: (i) an ordinary tile first-trial failure marking $x$ pending, or (ii) the selection of $x$ as an exterior heat pivot, immediately \emph{before} its suffix is read. On $\mathcal{S}$, there was such a stop for every terminal site $x \notin A$: a site first enters a pending core only through an ordinary failure, or because it was inspected as a pivot in a clearing that was rolled back, and a successful clearing deletes only its core and the pivots that it inspected. Neither stopping rule conditions on eventual success. We count only stops at stages $n_0<j\le J$. On $\mathcal{S}$ this loses nothing, since every terminal site becomes terminal at a clearing stage $j\le J$, and a later first-trial failure aborts the construction.

At post-sweep stage $j > n_0$, a stop of type~(i) has probability at most $\exp(-4^{cj})$ by the first-trial bound for the tile containing $x$. A stop of type~(ii) requires a pending snapshot site within distance $\ell_j/2$ of $x$, where $\ell_j = 4^{4j}$ (\cite[Lemma~7.2(2)]{OAI}). Each candidate site was pending after stage $j-1$, which has probability at most $\exp(-4^{c_h(j-1)})$ by \cite[Proposition~8.1]{OAI} (and is impossible at $j-1 = n_0$), or it was marked by a tile failure in sweep $j$. By a union bound over the at most $C 4^{4dj}$ sites within $\ell_j/2$, the total probability of a stop at stage $j$ is at most $\exp(-4^{cj})$, after reducing $c > 0$.

At a stop through stage $j$, the ordinary sweeps have queried at most $j - n_0$ binary digits of $V_x$ (including any digit causing the first failure), and no entire suffix at $x$ has been queried. The stop is a stopping time of the retained-history filtration, so by \cite[Lemma~2.2]{OAI}, conditionally on the stopped history, the unqueried digits of $V_x$ keep their independent fair law, also after further conditioning on $(V_y)_{y \neq x}$. Hence, under this conditioning, the site energy $\lambda V_x$ has a uniform density on its remaining interval bounded by $2^{j-n_0}/(2\lambda) \le C 2^j$. We condition separately on each finite decision index and apply rank-one spectral averaging \cite[Lemma~9.1]{OAI}, which is stated there for Borel sets and extends to nonnegative $h$ by monotone approximation. In this way we obtain \eqref{eq:first_exposure} with $\epsilon_*(\lambda) = C\sum_{j > n_0} 2^j\exp(-4^{cj})$.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{prop:joint_transfer}]
We use the notation $f = f_{r_{\mathrm{free}}(E)}$ and the four steps from $f(B)$ to $P^*SP$ described after the proposition. On $\mathcal{S}$ we have $f(B_A) = (B_A^{-1} - r_{\mathrm{free}}(E)I)^{-1}$, and in the second step $P^* f(P B' P^*) P = f(P^* P B' P^* P)$, since $f(0)=0$.

We begin with the fourth step. On $\mathcal{S}$, $S - f(B_A) = f(B_A)(R - r_{\mathrm{free}}(E)I)S$. Since $\|f(B_A)\|_{\mathrm{op}} \le C$ and $\|S\|_{\eta,2}^2 = N^{-1}\sum_{i\in A}(\mathcal{F}\1)_i \le C N^{-1}\sum_{i\in A} q_i \le C'$ (from $p_i \ge c$ and $\mathcal{F}p = q$), replacing $R$ by $r_{\mathrm{free}}(E)I$ costs at most $C\omega_r(\lambda)^2$ in squared $\|\cdot\|_{\eta,2}$-norm.

Set $\varepsilon := \lambda^2$, $Q_\varepsilon := \1_{\{|H_m - E| \le \varepsilon\eta\}}$, and $B' := B(I - Q_\varepsilon)$. Own-site averaging \cite[Lemma~9.1]{OAI} summed over $T_m$ gives $\E[\rank Q_\varepsilon] \le N\varepsilon\eta/\lambda = N\lambda\eta$. Since both $\rank(B - B')$ and $\rank(P^* B_A P - P^* P B' P^* P)$ are bounded by $\rank Q_\varepsilon$, \eqref{eq:f_bounds} bounds the errors of the first and the third step by $C\lambda$ in squared $\|\cdot\|_{\eta,2}$-norm.

It remains to treat the second step. By \eqref{eq:f_bounds} and self-adjointness of $B'$,
\[
  \bigl\|f_{r_{\mathrm{free}}(E)}(B') - f_{r_{\mathrm{free}}(E)}(P^* P B' P^* P)\bigr\|_{\eta,2}^2
  \le C\bigl\|B' - P^* P B' P^* P\bigr\|_{\eta,2}^2
  \le 4C\bigl\|(I - P^*P)B'\bigr\|_{\eta,2}^2.
\]
Applying Lemma~\ref{lem:first_exposure} with $h(v) = \eta^2 |v - E|^{-2}\1_{\{|v-E|>\varepsilon\eta\}}$ gives
\[
  \E\bigl[\1_{\mathcal{S}}\|(I - P^*P)B'\|_{\eta,2}^2\bigr]
  \le \frac{\epsilon_*(\lambda)}{\eta}\int_{|v-E|>\varepsilon\eta}\frac{\eta^2\dd v}{|v-E|^2}
  = \frac{2\epsilon_*(\lambda)}{\lambda^2}.
\]
On $\mathcal{S}^c$, $\|\eta G^{(m)}(E + \eta r_{\mathrm{free}}(E))\|_{\eta,2}^2 \le C\eta^{-1}$ deterministically, so $\mathcal{S}^c$ contributes at most $C\eta^{-1}\P(\mathcal{S}^c) \le C\eta^{-1}\exp(-4^{bm})$, which vanishes uniformly over all $m \ge n_0$ as $\lambda \downarrow 0$ because $\eta \asymp 4^{-m}$ and $4^m\exp(-4^{bm}) \le 4^{n_0}\exp(-4^{bn_0})$. This proves \eqref{eq:transferjoint}.

Finally, \eqref{eq:rowtransfer} follows from \eqref{eq:transferjoint} by $||u|^2 - |w|^2| \le |u-w|(|u|+|w|)$, Cauchy--Schwarz over $(x,y,\omega)$, and the uniform bound $\E\|P^*SP\|_{\eta,2}^2 \le C'$.
\end{proof}

\section{Proofs of Lemma~\ref*{lem:uniform_r} and Proposition~\ref*{prop:boltzmann}}\label{app:symbol}

\begin{proof}[Proof of Lemma~\ref{lem:uniform_r}]
At stage $n_0$, $r \equiv r_{\mathrm{init}}$ (\cite[Proposition~3.6]{OAI}). By Proposition~\ref{prop:continuous_eta}(3), the numbers $r_i$ change only at the end of a stage, by at most $C t_n^{0.35\delta}$ per stage. Summing over $n \ge n_0$ ($t_n \asymp 4^{-n}$, $t_0 \asymp \lambda^2$) yields $|r_i - r_{\mathrm{init}}| \le C t_0^{0.35\delta} \le C'\lambda^{0.7\delta}$. The bound $|r_{\mathrm{init}} - r_{\mathrm{free}}(E)| \le C t_0\log(1/t_0)$ follows from \cite[Lemma~3.5 and Proposition~3.6]{OAI}, and combining with the final-sweep lag $|q_i - p_i| \le C\eta^{0.42\delta} \le C\lambda^{0.84\delta}$ gives $|q_i - p_{\mathrm{init}}| \le C\lambda^{0.7\delta}$.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{prop:boltzmann}]
Write $E' := E + t_0\Re r_{\mathrm{init}}$, define the holomorphic continuation
\[
  h_k(q) := \frac{1}{\bigl(a(q) - E' - i\gamma_{\mathrm{init}}\bigr)\bigl(a(q - k) - E' + i\gamma_{\mathrm{init}}\bigr)}
\]
(which equals $R(q)\overline{R(q-k)}$ for real $q \in \T^d$), and set $I(k) := t_0 \int_{\T^d} h_k(q)\,\frac{\dd q}{(2\pi)^d}$. Because $a(q) = -2\sum_{j=1}^d \cos q_j$ is entire and satisfies $|a(q'+iq'') - a(q')| \le 4d|q''|_\infty$ whenever $|q''|_\infty \le 1/4$, on the complex strip $\{q = q'+iq'' \in (\C/2\pi\Z)^d : |q''|_\infty \le \gamma_{\mathrm{init}}/(8d)\}$ (for $\gamma_{\mathrm{init}} \le 1$) we have $|\Im(a(q) - E' \mp i\gamma_{\mathrm{init}})| \ge \gamma_{\mathrm{init}}/2$, so $h_k$ is holomorphic there with $|h_k(q)| \le 4/\gamma_{\mathrm{init}}^2$. Shifting each integration contour $q_j \mapsto q_j - i\operatorname{sgn}(x_j)\gamma_{\mathrm{init}}/(8d)$ bounds every Fourier coefficient of $h_k$ by $|\widehat{h}_k(x)| \le 4\gamma_{\mathrm{init}}^{-2} e^{-\gamma_{\mathrm{init}}|x|_1/(8d)}$. By Poisson summation on $\T_L^d$,
\[
  |\widehat{F}_0(k) - I(k)|
  = t_0\Bigl|\sum_{y \in \Z^d \setminus \{0\}} \widehat{h}_k(L y)\Bigr|
  \le \frac{4 t_0}{\gamma_{\mathrm{init}}^2}\sum_{y \in \Z^d \setminus \{0\}} e^{-\gamma_{\mathrm{init}} L |y|_1/(8d)}
  \le C_d\,\gamma_{\mathrm{init}}^{-1}\,e^{-\gamma_{\mathrm{init}} L/(8d)}.
\]
Since $\widehat{F}_0(0) = 1$, writing $1 - \widehat{F}_0(k) = (I(0) - I(k)) + (\widehat{F}_0(0) - I(0)) - (\widehat{F}_0(k) - I(k))$ transfers the analysis to $I(0) - I(k)$ up to $O(\gamma_{\mathrm{init}}^{-1} e^{-\gamma_{\mathrm{init}} L/(8d)})$.

Since $I$ is smooth and even, Taylor's theorem gives $I(0) - I(k) = -\frac{1}{2}\sum_{a,b} k_a k_b\,\partial_a\partial_b I(0) + O(|k|^3 \sup_{|u| \le |k|} |\nabla^3 I(u)|)$. Integrating by parts on $\T^d$ in $\partial_{k_b} I(k) = -t_0\int_{\T^d} R(q)\partial_{q_b}\overline{R(q-k)}\,\frac{\dd q}{(2\pi)^d} = t_0\int_{\T^d}(\partial_{q_b}R(q))\overline{R(q-k)}\,\frac{\dd q}{(2\pi)^d}$ and differentiating once more in $k_a$ at $k = 0$ yields the exact positive identity
\[
  -\partial_a\partial_b I(0)
  = t_0\int_{\T^d} (\partial_{q_b} R(q))(\partial_{q_a}\overline{R(q)})\,\frac{\dd q}{(2\pi)^d}
  = t_0\int_{\T^d} v_a(q) v_b(q)\,|R(q)|^4\,\frac{\dd q}{(2\pi)^d}.
\]
Localizing near the smooth shell $S_{E'}$ via \cite[Lemma~3.5]{OAI} (away from the shell the integrand is $O(1)$, contributing $O(t_0)$) and applying the coarea formula with $\int_{\R}(x^2 + \gamma^2)^{-2}\dd x = \pi/(2\gamma^3)$ and absolute first-moment remainder $\int_{\R}|x|(x^2+\gamma^2)^{-2}\dd x = \gamma^{-2}$, the smooth variation of $\rho_0(E'+x)\langle v_a v_b\rangle_{S_{E'+x}}$ around $x = 0$ contributes relative error $O(\gamma_{\mathrm{init}})$. Since $t_0\pi\rho_0(E') = \gamma_{\mathrm{init}}(1 + O(\gamma_{\mathrm{init}}\log(1/\gamma_{\mathrm{init}})))$, $|E' - E| = O(t_0)$, and hyperoctahedral symmetry gives $\langle v_a v_b\rangle_{S_E} = (\langle|v|^2\rangle_{S_E}/d)\,\delta_{ab}$, we obtain
\[
  -\frac{1}{2}\partial_a\partial_b I(0)
  = \frac{\langle|v|^2\rangle_{S_E}}{4d\,\gamma_{\mathrm{init}}^2}\,\delta_{ab}
    \bigl(1 + O(\gamma_{\mathrm{init}}\log(1/\gamma_{\mathrm{init}}))\bigr).
\]
For $|u| \le c\gamma_{\mathrm{init}}$ with $c > 0$ small, $|a(q-u) - a(q)| \le 2\sqrt{d}|u| \le \gamma_{\mathrm{init}}/2$, so $|R(q-u)| \le 2|R(q)|$, and differentiating three times bounds $\sup_{|u| \le c\gamma_{\mathrm{init}}} |\nabla^3 I(u)| \le C t_0\int_{\T^d}(1 + |R(q)|^5)\frac{\dd q}{(2\pi)^d} = O(\gamma_{\mathrm{init}}^{-3})$. This proves \eqref{eq:F0_quad}.

For \eqref{eq:m_tau_limit}, observe that $L = 4^{20m}$, $\gamma_{\mathrm{init}} \ge c\,4^{-n_0} \ge c\,4^{-m}$, and $\tau = \eta/t_0 \ge c'\,4^{-m}$, so $\gamma_{\mathrm{init}} L \ge c\,4^{19m}$ and the grid error divided by $\tau$ is at most $C_d\,\gamma_{\mathrm{init}}^{-1}\,4^m \exp(-c\,4^{19m}) \to 0$ uniformly over all $m \ge n_0$. Similarly, the rounding shift $|k - \lambda\xi\sqrt{2\eta_{\mathrm{eff}}/\alpha}| \le \pi\sqrt{d}/L$ satisfies $L^{-1}/(\lambda\sqrt{\eta_{\mathrm{eff}}}) = O(4^{-19m}) \to 0$ (since $\lambda \gtrsim 4^{-m/2}$). Since $t_0 = (\lambda^2/3)(1 + o(1))$, $p_{\mathrm{init}} = \pi\rho_0(E) + o(1)$, and $\gamma_{\mathrm{init}} = (\pi\rho_0(E)\lambda^2/3)(1 + o(1))$, we obtain
\[
  \frac{1 - \widehat{F}_0(k)}{\tau}
  = \frac{\langle|v|^2\rangle_{S_E}\,|k|^2}{4d\,\gamma_{\mathrm{init}}\,\eta_{\mathrm{eff}}}\,(1 + o(1)) + o(1)
  = \frac{3\langle|v|^2\rangle_{S_E}\,|\xi|^2}{2\pi d\,\rho_0(E)\,\alpha}\,(1 + o(1)) + o(1)
  = \frac{D_0(E)\,|\xi|^2}{\alpha} + o(1).
\]
Substituting into \eqref{eq:m_tau} proves \eqref{eq:m_tau_limit}.
\end{proof}

\section{Proof of Proposition~\ref*{prop:row_accuracy}}\label{app:infinite}

\begin{proof}[Proof of Proposition~\ref{prop:row_accuracy}(1)]
If $k = 0$ then $\varphi_i(0) = 1 = 1 - m_\tau(0)$ identically, so assume $k \neq 0$. Let $D^A_{\mathrm{ref}} := \Schur_{A^c}(D_{\mathrm{ref}})$ be the Schur complement of $D_{\mathrm{ref}}$ onto $\ell^2(A)$. By Lemma~\ref{lem:telescope}(1) and \cite[(6)]{OAI} applied to $D_{\mathrm{ref}}$, on $\ell^2(A)$ modulo constants we have $(1 + \varepsilon_{\mathrm{form}})^{-1}D^A_{\mathrm{ref}} \le \mathcal{D} \le (1 - \varepsilon_{\mathrm{form}})^{-1}D^A_{\mathrm{ref}}$. Let $h \in \ell^2(T_m)$ be the $D_{\mathrm{ref}}$-harmonic extension of $f = \chi_k|_A$ across $A^c$: $h|_A = f$ and $(D_{\mathrm{ref}} h)|_{A^c} = 0$. Because $D_{\mathrm{ref}} = p_{\mathrm{init}}^2(I - Q)$ has constants as its full kernel and $Q$ is doubly stochastic and nonnegative, the finite $Q$-walk hits the nonempty set $A$ almost surely, so every $h_x$ ($x \in A^c$) is a probability-weighted convex combination of $\{f_y : y \in A\}$ and hence $|h_x| \le \max_{y \in A}|f_y| = N^{-1/2}$. Setting $w := \chi_k - h$, we have $\supp(w) \subset A^c$ and $|w_x| \le 2 N^{-1/2}$, so $\|w\|_2 \le 2\delta_T^{1/2}$. By the variational definition of the Schur complement, $D^A_{\mathrm{ref}} f = (D_{\mathrm{ref}} h)|_A = (D_{\mathrm{ref}}\chi_k)|_A - (D_{\mathrm{ref}} w)|_A$, and since $\|D_{\mathrm{ref}}\|_{\mathrm{op}} \le 2p_{\mathrm{init}}^2$,
\[
  \|D^A_{\mathrm{ref}} f - p_{\mathrm{init}}^2 m_\tau(k)\,\chi_k|_A\|_2
  \le \|D_{\mathrm{ref}} w\|_2 \le 4 p_{\mathrm{init}}^2\,\delta_T^{1/2}.
\]
Furthermore, $D^A_{\mathrm{ref}}(f) = D_{\mathrm{ref}}(h) \le D_{\mathrm{ref}}(\chi_k) = p_{\mathrm{init}}^2 m_\tau(k)$ and $\|D^A_{\mathrm{ref}}\|_{\mathrm{op}} \le \|D_{\mathrm{ref}}\|_{\mathrm{op}} \le 2 p_{\mathrm{init}}^2$. Writing $\mathcal{D} - D^A_{\mathrm{ref}} = (D^A_{\mathrm{ref}})^{1/2} \Delta (D^A_{\mathrm{ref}})^{1/2}$ with $\|\Delta\|_{\mathrm{op}} \le 2\varepsilon_{\mathrm{form}}$, we get
\[
  \|(\mathcal{D} - D^A_{\mathrm{ref}}) f\|_2
  \le 2\varepsilon_{\mathrm{form}}\|D^A_{\mathrm{ref}}\|_{\mathrm{op}}^{1/2}\,D^A_{\mathrm{ref}}(f)^{1/2}
  \le 2\sqrt{2}\,p_{\mathrm{init}}^2\,\varepsilon_{\mathrm{form}}\,m_\tau(k)^{1/2}
  \le 4\,p_{\mathrm{init}}^2\,\varepsilon_{\mathrm{form}},
\]
using $m_\tau(k) \le 2$.
Combining the two bounds and using \eqref{eq:row_identity} together with $|\chi_k(i)| = N^{-1/2}$ gives
\[
  \frac{1}{N}\sum_{i \in A}\bigl|p_i q_i(1 - \varphi_i(k)) - p_{\mathrm{init}}^2 m_\tau(k)\bigr|^2
  = \|\mathcal{D} f - p_{\mathrm{init}}^2 m_\tau(k)\chi_k|_A\|_2^2
  \le C p_{\mathrm{init}}^4(\varepsilon_{\mathrm{form}}^2 + \delta_T).
\]
By Lemma~\ref{lem:uniform_r}, $|p_i q_i - p_{\mathrm{init}}^2| \le C p_{\mathrm{init}}^2 \lambda^{0.7\delta}$, and $|1 - \varphi_i(k)| \le 2$. Dividing by $p_{\mathrm{init}}^2$ yields \eqref{eq:active_row_l2}.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{prop:row_accuracy}(2)]
We first prove the limit on the torus. Pick a grid frequency $k' \in \T_L^d$ with $|k - k'| \le \pi\sqrt{d}/L$. On $\mathcal{S}$ and for $i \in A$, $\eta\sum_{j \in A}|g_{ij}|^2 e^{ik'\cdot(j-i)} = \sum_{j \in A}\mathcal{F}_{ij} e^{ik'\cdot(j-i)}$. Since $\sum_{j\in A}\mathcal{F}_{ij} \le C q_i \le C'$ and $\max_{j\in A}|p_j/p_{\mathrm{init}} - 1| = O(\lambda^{0.7\delta})$, replacing $1$ by $p_j/p_{\mathrm{init}}$ changes this sum by $O(\lambda^{0.7\delta})$, leaving $(q_i/p_{\mathrm{init}})\varphi_i(k') = \varphi_i(k') + O(\lambda^{0.7\delta})$. Therefore, by \eqref{eq:active_row_l2}, Cauchy--Schwarz, $\delta_T = o_\lambda(1)$, and $\P(\mathcal{S}^c) = o_\lambda(1)$,
\[
  \E\Bigl[\frac{1}{N}\sum_{x \in T_m}\Bigl|\frac{1}{\eta}\sum_{y \in T_m}|(P^* S P)_{xy}|^2 e^{ik'\cdot(y-x)} - (1 - m_\tau(k'))\Bigr|\Bigr] = o_\lambda(1).
\]
Combining with Proposition~\ref{prop:joint_transfer} \eqref{eq:rowtransfer} (since $|e^{ik'\cdot(y-x)}| = 1$) and using translation invariance of the torus law of $H_m$ gives
\[
  \E\Bigl|\eta\sum_{y \in T_m} e^{ik'\cdot y}\bigl|G^{(m)}\bigl(E + \eta r_{\mathrm{free}}(E)\bigr)_{0y}\bigr|^2 - (1 - m_\tau(k'))\Bigr| = o_\lambda(1).
\]
Next we pass from the torus to $\Z^d$. We couple $T_m$ (identified with $[-L/2,L/2)^d \cap \Z^d$) to $\Z^d$ using identical potentials on $[-L/2,L/2)^d$. Write $z_0 := E + \eta r_{\mathrm{free}}(E)$ and $\eta' := \Im z_0 = \eta p_{\mathrm{free}}(E) \asymp 4^{-m}$. Conjugating $H - z_0$ by $e^{\kappa_0\min(|x|_1, M)}$ with $\kappa_0 = \min\{1, \eta'/(8d)\}$ perturbs the nearest-neighbor hopping by norm at most $\eta'/2$, so letting $M \to \infty$ gives the weighted column bound $\|e^{\kappa_0|x|_1} G(z_0) e_0\|_2 \le 2/\eta'$ (and identically on $T_m$ with periodic $\ell^1$-distance), hence
\[
  \sum_{|x|_1 > R}\bigl|G(z_0)_{0x}\bigr|^2 \le 4\,\eta'^{-2}\,e^{-2\kappa_0 R}
\]
deterministically. Cutting the boundary bonds of $[-L/2,L/2)^d$ (at distance $\ge L/2 - 1$ from $0$) and applying the resolvent identity together with the weighted column bound gives $\sum_{x \in \Z^d}|G(z_0)_{0x} - G^{(m)}(z_0)_{0x}|^2 \le C\,\eta'^{-4}\,e^{-\kappa_0 L}$ deterministically (interpreting $G^{(m)}_{0x} = 0$ outside $[-L/2,L/2)^d$). Since $\kappa_0 L \ge c_1 4^{19m}$, Cauchy--Schwarz bounds the difference between the $T_m$ and $\Z^d$ Fourier sums at $k'$ by $O(\eta'^{-3} e^{-(\kappa_0/2) L}) \to 0$ deterministically.

Finally, on $\Z^d$, we switch from $k'$ to the continuum frequency $k$ by splitting at radius $R_m := \frac{10}{\kappa_0}\log(2/\eta') \ll L$:
\begin{itemize}
  \item For $|x|_1 > R_m$: $\eta\sum_{|x|_1 > R_m} |G(z_0)_{0x}|^2 \le C\eta'^{-1} e^{-2\kappa_0 R_m} \le C\eta'^9 \to 0$ deterministically.
  \item For $|x|_1 \le R_m$: $|e^{ik\cdot x} - e^{ik'\cdot x}| \le |k - k'|R_m \le C_1 (L\eta')^{-1}\log(2/\eta') \le C_2 4^{-18m}$, while $\eta\sum_{x \in \Z^d}|G(z_0)_{0x}|^2 = p_{\mathrm{free}}(E)^{-1}\Im G(z_0)_{00} \le C/\eta'$, so the inside error is at most $C_3 4^{-17m} \to 0$ deterministically.
\end{itemize}
Combining with Proposition~\ref{prop:boltzmann} \eqref{eq:m_tau_limit} (rescaling $\xi$ by $\sqrt{p_{\mathrm{free}}(E)/p_{\mathrm{init}}} = 1 + o(1)$, which remains in a compact set) proves \eqref{eq:phys_row_L1}.
\end{proof}

\section{Proofs of Lemmas~\ref*{lem:mass_comm} to~\ref*{lem:subadd}}\label{app:elementary}

\begin{proof}[Proof of Lemma~\ref{lem:mass_comm}]
Fourier inversion gives $F(A) = (2\pi)^{-1}\int_{\R}\widehat{F}(\xi)e^{i\xi A}\dd\xi$. For~(1), Duhamel's formula gives $\|e^{i\xi H} - e^{i\xi H_0}\|_{\mathrm{op}} \le |\xi|\,\|H - H_0\|_{\mathrm{op}} \le |\xi|\lambda$ deterministically (as $|V_x(\omega)| \le 1$); integrating against $(2\pi)^{-1}|\widehat{F}(\xi)|$ proves~(1). For~(2), $W_k$ commutes with $\lambda V_\omega$, so
\[
  ([W_k,H]\psi)(x) = -\sum_{j=1}^d\sum_{\sigma=\pm 1} e^{ik\cdot x}(1 - e^{i\sigma k_j})\psi(x+\sigma e_j),
\]
giving $\|[W_k, H]\|_{\mathrm{op}} \le 2\sum_{j=1}^d |1 - e^{ik_j}| \le 2\sqrt{d}|k|$. Duhamel's formula yields $\|[W_k, e^{i\xi H}]\|_{\mathrm{op}} \le 2\sqrt{d}|k|\,|\xi|$, and integrating proves~(2).
\end{proof}

\begin{proof}[Proof of Lemma~\ref{lem:plancherel}]
For $\phi = F(H)e_0$, the Bochner-integrable function $g(t) := \1_{t \ge 0} e^{-\eta_{\mathrm{phys}} t} U_t\phi$ has Fourier transform, with the sign convention $\widehat{g}(E) := \int_{\R} g(t) e^{iEt}\dd t$ for functions of time, $\widehat{g}(E) = \int_0^\infty e^{-it(H - E - i\eta_{\mathrm{phys}})}\phi\dd t = -i G(E+i\eta_{\mathrm{phys}})\phi$. Applying Hilbert-space Plancherel to $(g, W_k g)$ and multiplying by $2\eta_{\mathrm{phys}}$ gives \eqref{eq:plancherel_exact}.

Set $a_E := F(E)G(E+i\eta_{\mathrm{phys}})e_0$ and $b_E := G(E+i\eta_{\mathrm{phys}})(F(H) - F(E))e_0 = \varphi_E(H)e_0$, where $\varphi_E(u) := (F(u)-F(E))/(u-E-i\eta_{\mathrm{phys}})$. Since $\sigma(H) \subset [-2d-1,2d+1] = [-M+1,M-1]$: for $|E| \le M$, $|\varphi_E(u)| \le \|F'\|_\infty$ everywhere, so $\|b_E\|_2 \le \|F'\|_\infty$; for $|E| > M$, $F(E) = 0$ and $|u-E| \ge |E| - M + 1$ on $\sigma(H)$, so $\|b_E\|_2 \le \|F\|_\infty/(|E|-M+1)$. Integrating over $E \in \R$ yields $\int_{\R}\|b_E\|_2^2\dd E \le C_1(F)$. Meanwhile, by the Ward identity and the Poisson kernel integral,
\[
  \frac{\eta_{\mathrm{phys}}}{\pi}\int_{\R}\|a_E\|_2^2\dd E
  \le \|F\|_\infty^2 \cdot \frac{1}{\pi}\int_{\R}\Im G_{00}(E+i\eta_{\mathrm{phys}})\dd E
  = \|F\|_\infty^2.
\]
Using $\|W_k\|_{\mathrm{op}} = 1$, Cauchy--Schwarz, and $G_{x0} = G_{0x}$ (as $H$ is real symmetric) proves \eqref{eq:plancherel_replace}.
\end{proof}

\begin{proof}[Proof of Lemma~\ref{lem:energy_align}]
Set $\phi(E) := \Re r_{\mathrm{free}}(E)/p_{\mathrm{free}}(E) \in C^\infty(\overline{U})$, with $|\phi| \le C_0$ and $|\phi'| \le C_1$ on $\overline{U}$. For $0 < \eta_{\mathrm{phys}} \le \min\{\dist(K,U^c)/(2C_0),\,1/(2C_1)\}$, the map $E \mapsto \tilde{E} - \eta_{\mathrm{phys}}\phi(E)$ is a $1/2$-contraction mapping $\overline{B}(\tilde{E}, C_0\eta_{\mathrm{phys}}) \subset U$ into itself, hence has a unique fixed point $E(\tilde{E},\eta_{\mathrm{phys}}) \in U$. Matching real and imaginary parts yields the stated identity.
\end{proof}

\begin{proof}[Proof of Lemma~\ref{lem:subadd}]
Let $(T_y\phi)(x) := \phi(x-y)$ and $(\tau_y\omega)_x := \omega_{x-y}$. Then $T_x^* U_t(\omega) T_x = U_t(\tau_{-x}\omega)$, $T_x^* F(H(\omega)) T_x = F(H(\tau_{-x}\omega))$, and $T_x^* W_k T_x = e^{ik\cdot x} W_k$. Setting $C_s(\omega) := [W_k, U_s(\omega)]F(H(\omega))$, we have $T_x^* C_s(\omega) T_x = e^{ik\cdot x} C_s(\tau_{-x}\omega)$. Since $U_t$ commutes with $F(H)$,
\[
  \langle e_x, C_s(\omega) U_t(\omega) e_0\rangle
  = \langle e_0, (T_x^* C_s(\omega) T_x)(T_x^* U_t(\omega) T_x) e_{-x}\rangle
  = e^{ik\cdot x}\langle e_0, C_s(\tau_{-x}\omega) U_t(\tau_{-x}\omega) e_{-x}\rangle.
\]
Taking $|\cdot|^2$, applying $\E$, and summing over $x \in \Z^d$ via Tonelli's theorem and $\tau_{-x}\omega \stackrel{d}{=} \omega$:
\[
  \E\|C_s U_t e_0\|_2^2
  = \sum_{x \in \Z^d}\E|\langle e_0, C_s(\omega) U_t(\omega) e_{-x}\rangle|^2
  = \E\|(C_s U_t)^* e_0\|_2^2 = \E\|U_t^* C_s^* e_0\|_2^2 = \E\|C_s^* e_0\|_2^2,
\]
since $U_t^*$ is unitary. Setting $t = 0$ gives $\E\|C_s e_0\|_2^2 = \E\|C_s^* e_0\|_2^2$, proving~(1).

For~(2), $[W_k, U_{-s}] = -U_{-s}[W_k, U_s]U_{-s}$ and~(1) give $\psi_k(-s) = \psi_k(s)$; $[W_k, U_{u+v}] = [W_k, U_u]U_v + U_u[W_k, U_v]$, Minkowski's inequality, unitarity of $U_u$, and~(1) give $\psi_k(u+v) \le \psi_k(u) + \psi_k(v)$.

For~(3), for $s \in [0,h]$, integrating $\psi_k(s) = \psi_k((u+s)-u) \le \psi_k(u+s) + \psi_k(u)$ over $u \in [0,h]$ yields $h\psi_k(s) \le 2\int_0^{2h}\psi_k(u)\dd u$.

For~(4), $Z_{t+s,k}(\omega) - Z_{t,k}(\omega) = \langle U_t F(H) e_0, U_s^*[W_k, U_s]U_t F(H) e_0\rangle$, so Cauchy--Schwarz in $\ell^2(\Z^d)$ and $L^2(\P)$ together with~(1) yields~(4).

For~(5), since $W_k e_0 = e_0$, $[W_k, U_u]F(H)e_0 = (W_k - I)U_u F(H)e_0 - U_u[W_k, F(H)]e_0$. By Lemma~\ref{lem:mass_comm}(2) and $\|(W_k - I)U_u F(H)e_0\|_2^2 = 2(Z_{u,0}(\omega) - \Re Z_{u,k}(\omega)) \ge 0$, setting $f(u) := \E[Z_{u,0} - \Re Z_{u,k}] \ge 0$ and applying Cauchy--Schwarz in~(3) gives
\[
  \sup_{0 \le s \le h}\psi_k(s)
  \le \frac{4}{\sqrt{h}}\left(\int_0^{2h} f(u)\dd u\right)^{1/2} + 4 C_F^{(2)}|k|.
\]
With $\eta = 1/(2h)$, $2\eta u \le 2$ on $[0,2h]$ (so $1 \le e^2 e^{-2\eta u}$) and $1/h = 2\eta$, yielding \eqref{eq:psi_laplace}.
\end{proof}

\section{Proofs of Lemmas~\ref*{lem:local_rec} to~\ref*{lem:active_tails} and Proposition~\ref*{prop:bothfixed}}\label{app:tails}

\begin{proof}[Proof of Lemma~\ref{lem:local_rec}]
Let $T_j \subset T_m$ be the sites already terminal after clearing stage $j$. For any vector $v$ on $T_m$, set $w := (H_m - E)v$. At any $x \in T_j$, we solve the nearest-neighbor equation $((H_m - E)v)(x+e_1) = w(x+e_1)$ for $v(x)$ and obtain
\[
  v(x) = (\lambda V_{x+e_1} - E)v(x+e_1)
         - \sum_{\substack{y \sim x+e_1 \\ y \neq x}} v(y) - w(x+e_1).
\]
In a lift to $\Z^d$, every argument of $v$ on the right has first coordinate strictly larger than $x_1$ (by $1$ or $2$). We iterate this substitution whenever an argument of $v$ lies in $T_j$. Consecutive terminal arguments lie at graph distance at most $2$ and hence have distance zero in the collapsed metric $d_{\mathrm{term}}$ after stage $j$. By \eqref{eq:terminalgeometry}, every terminal reached stays within graph distance $2 t_j^{-1.03}$ of the starting vertex $x$. For fixed $j$ and sufficiently large $m$, this ball enlarged by two layers embeds isometrically in $\Z^d$, even if it crosses a periodic seam. Since the first coordinate increases strictly, the iteration ends within at most $C 4^{1.03j}$ steps. The resulting expression for $v(x)$ uses only values of $w$ and of $v$ outside $T_j$, all within graph radius $r_j := C 4^{1.03j}$ of $x$.

We keep every final active site $x \in A$ with its identity row $e_x^* P$, and we keep every $x \in T_j$ whose $r_j$-ball misses all deletions after stage $j$, so that every argument outside $T_j$ lies in the final active set $A$. We set all remaining rows to zero. This yields \eqref{eq:localrecovery}, where $\Pi$ is the coordinate projection onto the kept sites. For fixed $j$, the number of terms and all coefficients in each row are bounded, since the degree and the potentials are bounded, and the number of nonzero entries in each column is bounded because the range is at most $r_j$. Hence $\|L_j\|_{\mathrm{op}}, \|J_j\|_{\mathrm{op}} \le C_j$. By the packing bound from Proposition~\ref{prop:continuous_eta}(4), the fraction of unkept sites is at most
\[
  b_j := C(1 + r_j)^d \sum_{l > j} 4^{-l(8d - 1 - 0.46\delta)} \longrightarrow 0 \qquad (j \to \infty). \qedhere
\]
\end{proof}

\begin{proof}[Proof of Lemma~\ref{lem:approxY}]
By the joint measurability noted at the end of the proof of Proposition~\ref{prop:continuous_eta}, $\Pi$, $L_j$, and $J_j$ depend measurably on $E$, the potentials and the auxiliary variables, and all norm/range bounds are uniform in them. (Joint measurability is not essential: every bound below holds at each fixed $E$ with a majorant that is measurable in $E$, so the $E$-integrals of auxiliary quantities may also be read as upper integrals.) First, on $\mathcal{S}$, we multiply \eqref{eq:localrecovery} on the right by $B\Pi$ and its adjoint $\Pi = P^* L_j^* + (H_m - E)J_j^*$ on the left by $L_j P B$. Since $(H_m - E)B = B(H_m - E) = \eta I$, we obtain the exact identity
\[
  \Pi B \Pi - Y_j = \eta J_j \Pi + \eta L_j P J_j^*.
\]
Since $\|J_j\|_{\mathrm{op}}, \|L_j\|_{\mathrm{op}} \le C_j$, we have $\|\Pi B \Pi - Y_j\|_{\eta,2}^2 \le C_j' \eta$, so \eqref{eq:f_bounds} gives $\|f_i(\Pi B \Pi) - f_i(Y_j)\|_{\eta,2}^2 \le C_j'' \eta \to 0$ as $\eta \downarrow 0$ for each fixed $j$.

To compare $f_i(B)$ with $f_i(\Pi B \Pi)$, fix $0 < \varepsilon < 1$, let $Q_\varepsilon := \1_{\{|H_m - E| \le \varepsilon\eta\}}$, and set $B' := B(I - Q_\varepsilon)$. Because each eigenvalue of $H_m$ lies in $[E - \varepsilon\eta, E + \varepsilon\eta]$ for a set of $E \in K$ of measure at most $2\varepsilon\eta$, integrating the rank bound in \eqref{eq:f_bounds} over $K$ bounds both truncation errors ($f_i(B)$ vs.\ $f_i(B')$ and $f_i(\Pi B \Pi)$ vs.\ $f_i(\Pi B' \Pi)$) by $C\varepsilon$. For the remainder $B'$, using $\eta^2(v-E)^{-2}\1_{\{|v-E|>\varepsilon\eta\}} \le (1+\varepsilon^{-2})\eta^2/((v-E)^2+\eta^2)$,
\[
  \|(I - \Pi)B'\|_{\eta,2}^2
  \le \frac{1 + \varepsilon^{-2}}{N}\sum_{x : \Pi_{xx} = 0} \Im G^{(m)}(E+i\eta)_{xx},
\]
and the same bound controls $\|B'(I - \Pi)\|_{\eta,2}^2$.

We show that the random variable $(E,\omega,x) \mapsto \Im G^{(m)}(E+i\eta)_{xx}$ (with $x$ uniform on $T_m$) is uniformly integrable on $K \times \Omega \times T_m$ as $\eta \downarrow 0$. Coupling any site $x \in T_m$ to the origin $0 \in \Z^d$ on the centered period cube, the resolvent comparison \cite[(175)]{OAI} shows $|\Im G^{(m)}(E+i\eta)_{xx} - \Im G(E+i\eta)_{00}| \to 0$ uniformly since $\eta L \asymp 4^{19m}$. By \cite[Theorem~1.1]{OAI}, the infinite-volume spectral measure $\mu_{e_0}$ almost surely has an integrable density $\varrho_\omega \in L^1(U)$ on an open neighborhood $U$ of $K$ inside $I_d$. Its Poisson integral $\Im G(E+i\eta)_{00}$ converges in $L^1(K)$ to $\pi\varrho_\omega(E)$ almost surely (the contribution from outside $U$ is $O_K(\eta)$). Because $\int_K \Im G(E+i\eta)_{00}\dd E \le \pi$ deterministically, dominated convergence gives $L^1(K \times \Omega)$ convergence, hence uniform integrability. Truncating at any height $M > 0$, the discarded rows ($\rank(I-\Pi) \le b_j N$) contribute at most $M b_j |K|$ from the truncated part plus a tail vanishing uniformly in $(\eta,j)$ as $M \to \infty$.

Applying \eqref{eq:f_bounds}, taking $\limsup_{\eta\downarrow 0}$, then $j \to \infty$, then $M \to \infty$, and finally $\varepsilon \downarrow 0$ (with the $\mathcal{S}^c$ contribution $O_K(\eta^{-1}\exp(-4^{bm})) \to 0$ by \eqref{eq:failure}) proves \eqref{eq:approxY}.
\end{proof}

\begin{proof}[Proof of Lemma~\ref{lem:active_tails}]
For~(1), let $W^{(l)}(x) := \exp(2\pi i x_l/L)$ for $l = 1,\dots,d$. By \eqref{eq:lowX} and the variational formula $\mathcal{D}(W^{(l)}|_A) = \sup_{y \perp \1_A}(2\Re\langle W^{(l)}|_A, y\rangle - \mathcal{X}(y))$ (enlarging the supremum to all neutral torus charges), we obtain $\mathcal{D}(W^{(l)}|_A) \le C_\lambda \eta^{-1}\langle W^{(l)}, \Lambda W^{(l)}\rangle \le C_\lambda' N / (\eta L^2)$. Since
\[
  2\mathcal{D}(W^{(l)}|_A) = \frac{1}{\eta}\sum_{x,y \in A} p_x p_y\,|W^{(l)}(x) - W^{(l)}(y)|^2\,|S_{xy}|^2
\]
and $|W^{(l)}(x) - W^{(l)}(y)|$ controls the periodic $l$-coordinate distance divided by $L$ (with $p_x \ge c$), summing over $l = 1,\dots,d$ gives \eqref{eq:activefar}.

For~(2), let $\ell(k) := 4\sum_{l=1}^d\sin^2(k_l/2)$ be the symbol of $\Lambda$. Set $h := \1_Q|_A$, $w_x := p_x^2$, $\bar{h} := (\sum_{x\in A} w_x h_x)/(\sum_{x\in A} w_x)$, and test on the neutral charge $y_x := w_x(h_x - \bar{h})$ ($x \in A$). Then $\langle h, y\rangle = \sum_{x\in A} |y_x|^2/p_x^2 = \sum_{A \cap Q} w_x - O(r^{2d}/N)$, with $\|y\|_1 \le C r^d$ and $\|y\|_2^2 \le C r^d$. Splitting the torus Fourier sum at frequency $1/r$ as in \cite[(9)--(10)]{OAI} (using $d \ge 3$) gives $\langle P^* y, \Lambda^+ P^* y\rangle \le C r^{d+2}$ (below $1/r$ using $|\widehat{y}(k)| \le \|y\|_1$ and $N^{-1}\sum_{0 < |k| \le 1/r} \ell(k)^{-1} \le C r^{2-d}$; above $1/r$ using Parseval and $\ell(k)^{-1} \le C r^2$). By $\mathcal{D}(h) \ge 2\langle h, y\rangle - \mathcal{X}(y)$, \eqref{eq:sharpX}, and $\sum_{A \cap Q} p_x q_x = \sum_{A \cap Q} w_x + O(r^d \eta^{0.42\delta})$,
\[
  \frac{1}{\eta}\sum_{x,y \in A \cap Q} p_x p_y |S_{xy}|^2
  = \sum_{A \cap Q} p_x q_x - \mathcal{D}(h)
  \le C r^d\bigl(\eta^\kappa + \eta r^2 + r^d/N\bigr).
\]
Dividing by $\min_x p_x^2 \ge c^2$ proves \eqref{eq:activenear}.
\end{proof}

\renewcommand{\theequation}{5.\arabic{equation}}
\setcounter{equation}{5}

\begin{proof}[Proof of Proposition~\ref{prop:bothfixed}]
Fix $j > n_0$ and work on $\mathcal{S}$. Set $\mathcal{G} := f_i(Y_j)$ and $\Gamma := L_j^* L_j$. Since $P L_j = I_A$, we have $I_A \le \Gamma \le C_j I_A$. Direct multiplication by $I - iY_j = I - i L_j B_A L_j^*$ verifies
\[
  \mathcal{G} = L_j \widetilde{S} L_j^*, \qquad \widetilde{S} := (B_A^{-1} - i\Gamma)^{-1}.
\]
This is the matrix $S = (B_A^{-1}-R)^{-1}$ with the damping $R$ replaced by $i\Gamma$. Both $\|\widetilde{S}\|_{\mathrm{op}}$ and $\|S\|_{\mathrm{op}}$ are uniformly bounded, since $\Gamma\ge I_A$ and $\Im R\ge c$. With $V := i\Gamma - R$ we have $\widetilde{S}^{-1} = S^{-1} - V$, and from the resolvent identities $\widetilde{S} = S + \widetilde{S} V S = S + S V \widetilde{S}$ and $\|S\|_{\eta,2} \le C$ we obtain $\|\widetilde{S}\|_{\eta,2} \le C_j$. For each phase $W = W^{(l)}$ with $W^{(l)}(x) := \exp(2\pi i x_l/L)$, write $[W, L_j] := W L_j - L_j W|_A$ for the rectangular commutator and suppress restrictions in the other commutators. Using $[W, \widetilde{S}] = -\widetilde{S}[W, \widetilde{S}^{-1}]\widetilde{S} = (I + \widetilde{S}V)[W,S](I + V\widetilde{S}) + \widetilde{S}[W,V]\widetilde{S}$ together with $\|[W, L_j]\|_{\mathrm{op}}, \|[W, V]\|_{\mathrm{op}} \le C_j/L$ (from bounded range and norm) and \eqref{eq:activefar}, we obtain $\|[W, \mathcal{G}]\|_{\eta,2} \le C_{j,\lambda}/(L\sqrt{\eta})$, and hence for every $b > 0$:
\begin{equation}\label{eq:Yfar}
  \frac{1}{N\eta}\sum_{\dist(x,y) > b/\sqrt{\eta}} |\mathcal{G}_{xy}|^2 \le \frac{C_{j,\lambda}}{b^2}.
\end{equation}

For the near tail, observe that in positive operator order, using $\widetilde{S} = (I + \widetilde{S}V)S$ and $\Im S = S^*(\Im R)S$,
\begin{equation}\label{eq:imaginary}
  0 \le \Im \widetilde{S} = \widetilde{S}^* \Gamma \widetilde{S} \le C_j S^* S \le C_j'\,\Im S,
  \qquad
  0 \le \Im \mathcal{G} \le C_j'\,L_j(\Im S)L_j^*.
\end{equation}
If $Q^+$ enlarges a cube $Q \subset T_m$ by the fixed propagation range $r_j$ of $L_j$, compressing \eqref{eq:imaginary} and using eigenvalue monotonicity gives $\|\1_Q(\Im \mathcal{G})\1_Q\|_{\mathrm{HS}} \le C_j''\|\1_{Q^+} S \1_{Q^+}\|_{\mathrm{HS}}$.

Now fix $0 < h < 1$ and split $\mathcal{G} = \mathcal{G}_{\mathrm{small}} + \mathcal{G}_{\mathrm{large}}$ spectrally according to $|Y_j| \le h$ and $|Y_j| > h$. On $|Y_j| > h$, $|\Re f_i(v)| \le h^{-1}\Im f_i(v)$, so both the real and imaginary parts of $\1_Q \mathcal{G}_{\mathrm{large}}\1_Q$ lie between $\pm h^{-1}\1_Q(\Im \mathcal{G})\1_Q$. Because $-D \le B_1 \le D$ with $D \ge 0$ implies $B_1 = D^{1/2} J D^{1/2}$ ($\|J\|_{\mathrm{op}} \le 1$) and hence $\|B_1\|_{\mathrm{HS}} \le \|D^{1/2}\|_{S_4}^2 = \|D\|_{\mathrm{HS}}$ by Schatten H\"older, we obtain
\[
  \|\1_Q \mathcal{G}_{\mathrm{large}}\1_Q\|_{\mathrm{HS}}^2 \le C_j h^{-2}\,\|\1_{Q^+} S \1_{Q^+}\|_{\mathrm{HS}}^2.
\]
On $|Y_j| \le h$, singular value monotonicity ($s_l(Y_j) = s_l(L_j P B P^* L_j^*) \le C_j s_l(B)$) gives
\[
  \|\mathcal{G}_{\mathrm{small}}\|_{\mathrm{HS}}^2
  \le \sum_l \min\bigl(h^2, s_l(Y_j)^2\bigr)
  \le \sum_{\xi \in \sigma(H_m)} \min\Bigl\{h^2,\, C_j\frac{\eta^2}{|\xi - E|^2}\Bigr\},
\]
whose integral over $E \in K$ is at most $C_j' N\eta h$ (integrating each summand over $\R$). Covering all pairs at distance $\le a/\sqrt{\eta}$ by at most $3^d N / r^d$ overlapping cubes of side at most $4r$ with $r = \lceil a/\sqrt{\eta}\rceil$ (for small $\eta$, $Q^+$ still has side $O(r)$) and applying \eqref{eq:activenear} to $\mathcal{G}_{\mathrm{large}}$ yields
\[
  \limsup_{\eta\downarrow 0}\int_K \E\frac{1}{N\eta}\sum_{\dist(x,y) \le a/\sqrt{\eta}} |\mathcal{G}_{xy}|^2\dd E
  \le C_{j,K}\bigl(h + h^{-2} a^2\bigr).
\]
Sending $a \downarrow 0$ and then $h \downarrow 0$, combining with \eqref{eq:Yfar} and Lemma~\ref{lem:approxY} (choosing $j$ large first, then keeping $j$ fixed in both tail limits), using torus stationarity of $f_i(B) = \eta G^{(m)}(E+i\eta)$, and passing from $T_m$ to $\Z^d$ via Combes--Thomas decay ($\eta L \asymp 4^{19m}$) proves \eqref{eq:bothfixed}.

Finally, let $F \in C_c^\infty(I_d)$ be nonzero and pick a compact interval $K \subset I_d$ containing $\supp(F)$. By Lemma~\ref{lem:plancherel} applied to $\1_D$ in place of $W_k$ (the proof is the same, and the bound is uniform in $D \subset \Z^d$),
\[
  2\eta\int_0^\infty e^{-2\eta t}\,\E\|\1_D U_t F(H) e_0\|_2^2\dd t
  = \frac{\eta}{\pi}\int_K |F(E)|^2\,\E\sum_{x \in D}|G(E+i\eta)_{x0}|^2\dd E + O_F(\sqrt{\eta}).
\]
Combined with \eqref{eq:bothfixed}, this yields \eqref{eq:abel_quant}. Setting $\eta = 1/T$ and using $T^{-1}\1_{[0,T]}(t) \le \frac{e^2}{2}\cdot 2\eta e^{-2\eta t}$ yields \eqref{eq:cesaro_quant}. Note that $m_\lambda = \E\|F(H)e_0\|_2^2 > 0$ because a nonempty open subinterval of $I_d$ where $|F| > c$ lies in the almost-sure spectrum (\cite[Theorem~1.1]{OAI}), and diagonal expectations are equal by stationarity.
\end{proof}

\section*{Acknowledgments}
This work was done overwhelmingly by AI models, under author's supervision and steer, variously using Anthropic's Claude, OpenAI's ChatGPT and Google's Gemini. The author assumes full responsibility for the correctness of this manuscript.

\end{document}